\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{microtype}
\PassOptionsToPackage{obeyspaces}{url}
\usepackage{xurl}
\usepackage[hidelinks,pdftitle={Tarpey's Gaussian Simplex Conjecture in Every Dimension},pdfauthor={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\ip}[2]{\langle #1, #2 \rangle}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\dist}{\mathcal{D}}
\newcommand{\val}{V}
\newcommand{\sm}{\mathrm{smooth}}
\newcommand{\pk}{\mathrm{peak}}
\newcommand{\win}{\mathrm{win}}
\newcommand{\wall}{\mathrm{wall}}
\newcommand{\tie}{\mathrm{tie}}
\newcommand{\jnt}{\mathrm{joint}}
\newcommand{\fac}{\mathrm{factor}}
\newcommand{\Skew}{\mathrm{Skew}}
\newcommand{\Bound}{\mathrm{Bound}}

\title{Tarpey's Gaussian Simplex Conjecture in Every Dimension}

\author{\small Human sponsor and submitter: Toru Tanaka\thanks{Human sponsor, project administrator, and submitter. No human authorship of the mathematical proof, Lean~4 formalization, or exposition is claimed, and none of the technical content has been verified or understood by a human at submission time. AI systems (OpenAI Codex, Google Gemini, and Anthropic Claude) were used across proof discovery, Lean~4 formalization, manuscript drafting, and pre-submission auditing (per-commit model identifiers were not logged in the upstream repository). The complete proof of Theorem~\ref{thm:main} is machine-checked inside the Lean~4 kernel (\nolinkurl{leanprover/lean4:v4.35.0}) with no external verifiers and no axioms beyond the three standard Lean axioms (\nolinkurl{propext}, \nolinkurl{Classical.choice}, \nolinkurl{Quot.sound}) in the public repository pinned at commit \nolinkurl{5091edcde44697858e988ef8a37c9df02d80f4da}; see Section~\ref{sec:formalization}.}\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $(E, \ip{\cdot}{\cdot})$ be a finite-dimensional real inner product space of dimension $d = \dim_{\R} E$ equipped with its standard Gaussian probability measure $\gamma$, and let $N \ge 2$ be an integer.
For any $N$-point codebook $c = (c_1, \dots, c_N) \in E^N$, its mean squared quantization distortion is $\dist(c) = \int_E \min_{i} \norm{x - c_i}^2\,d\gamma(x)$.
A conjecture attributed to Tarpey asserts that whenever $N \le d + 1$, a centered regular simplex scaled to its optimal radius is an optimal $N$-point quantizer of the standard Gaussian.
Previously this was proved (including uniqueness up to orthogonal transformations) for $N = 3$ in all dimensions $d \ge 2$ by Gou and Long and for $N = 4$ in $\R^3$ by Jandhyala.

We prove the optimality form of Tarpey's Gaussian simplex conjecture for every $N \ge 2$ and every dimension $d \ge N - 1$, together with the dimension-uniform distortion lower bound
\[
  \dist(b) \ge d - \frac{M_N^2}{1 - 1/N}
\]
valid for every $b \in E^N$ (allowing coincident codewords) in \emph{every} dimension $d \ge 0$ (and sharp whenever $d \ge N - 1$), where $M_N = \E[\max_{1 \le i \le N} Z_i]$ for i.i.d.\ standard normal variables $Z_1, \dots, Z_N$.
Whenever $N \le d + 1$, every centered regular simplex $c \in E^N$ with squared edge length $2 \alpha_N^2$, where $\alpha_N = M_N / (1 - 1/N) > 0$, attains this lower bound and therefore minimizes $\dist$ over all of $E^N$.
Our proof smooths the maximum score with independent standard normal noise at penalty scale $r > 0$ (equivalently, additive score noise of standard deviation $r$ after rescaling), lifts the codebook into $\R^{d+N+1}$ (whose ambient dimension exceeds $N$), and exploits the negative semidefiniteness of the second variation in an unused orthogonal direction to obtain a positive semidefinite face matrix.
Combining a quadratic-corrected Gaussian Pr{\'e}kopa--Leindler inequality for shared-label tie densities with a singular two-axis quantile comparison forces every smoothed maximizer in ambient dimension greater than $N$ to be either a centered regular simplex or collapsed to the origin; taking the zero-noise rescaling limit $r \to 0^+$ yields the sharp unsmoothed bound.
Uniqueness at zero noise is not asserted.
The complete proof is formally verified inside the Lean~4 kernel on top of Mathlib ($31$ modules, $3{,}653$ lines) using no axioms beyond the three standard Lean axioms.
\end{abstract}


\section{Introduction and Main Result}
\label{sec:intro}

Let $E$ be a finite-dimensional real inner product space of dimension $d := \dim_{\R} E$ equipped with its Borel $\sigma$-algebra and its standard Gaussian probability measure $\gamma = \gamma_E$, characterized by the property that for every orthonormal basis $(e_1, \dots, e_d)$ of $E$ the coordinates $\ip{e_1}{X}, \dots, \ip{e_d}{X}$ of $X \sim \gamma$ are independent standard normal random variables $\mathcal{N}(0,1)$.
For a finite nonempty index set $\iota$ of cardinality $N := |\iota|$ and an $N$-point \emph{codebook} (or \emph{quantizer}) $c : \iota \to E$, the \emph{mean squared quantization distortion} is
\begin{equation}
  \label{eq:distortion-def}
  \dist(c) := \int_E \min_{i \in \iota} \norm{x - c_i}^2\,d\gamma(x).
\end{equation}
In statistics, minimizers of $\dist$ are known as \emph{$N$ principal points} of $\gamma$, introduced by Flury~\cite{flury1990}; in probability and information theory, they are \emph{$L^2$-optimal $N$-point quantizers} of the standard Gaussian measure~\cite{graf_luschgy2000}.

For symmetric multivariate distributions, Tarpey~\cite{tarpey1995,tarpey1998} investigated self-consistent configurations (stationary points of $\dist$ in which each codeword equals the conditional mean of its Voronoi cell), and Gou and Long~\cite{gou_long2026} (see also~\cite{jandhyala2026}) attribute to Tarpey~\cite[\S 5.1]{tarpey1998} the conjecture that the centered regular simplex yields $N = d + 1$ optimal principal points of the standard normal distribution in $\R^d$.
For any codebook $b : \iota \to E$ in ambient dimension $d \ge N - 1$, fixing any $i_0 \in \iota$, choosing an $(N - 1)$-dimensional subspace $W \subseteq E$ containing $\mathrm{span}\{b_i - b_{i_0} : i \in \iota\}$, and decomposing $b_i = v_i + w$ with $v_i \in W$ and $w \in W^\perp$ gives $\dist_E(b) = \dist_W(v) + (d - (N - 1)) + \norm{w}^2$ by orthogonal Gaussian independence, reducing the regime $N \le d + 1$ to dimension $N - 1$ (our proof below also establishes the distortion lower bound directly in every dimension $d \ge 0$ via Proposition~\ref{prop:value-le}).

To state the sharp value cleanly, let $N = |\iota| \ge 2$, define the \emph{simplex shape factor}
\begin{equation}
  \label{eq:shape-def}
  \sigma_N := 1 - \frac{1}{N} > 0,
\end{equation}
and define the \emph{expected Gaussian maximum}
\begin{equation}
  \label{eq:price-def}
  M_N := \int_{\R^\iota} \max_{i \in \iota} z_i\,d\gamma_{\R^\iota}(z),
\end{equation}
where $\gamma_{\R^\iota}$ is the standard Gaussian measure on $\R^\iota$ (so $(z_i)_{i \in \iota}$ are i.i.d.\ $\mathcal{N}(0,1)$).
We also set the \emph{optimal radius factor} and \emph{optimal Gaussian improvement} to
\begin{equation}
  \label{eq:radius-opt-def}
  \alpha_N := \frac{M_N}{\sigma_N}, \qquad V_N^* := \frac{M_N^2}{2\sigma_N}.
\end{equation}
Our main theorem establishes the optimality form of Tarpey's Gaussian simplex conjecture for every $N \ge 2$ and every dimension $d \ge N - 1$, together with the dimension-uniform distortion lower bound in all dimensions.

\begin{theorem}[Tarpey's Gaussian simplex conjecture in every dimension]
\label{thm:main}
Let $\iota$ be a finite set of cardinality $N = |\iota| \ge 2$, and let $E$ be a finite-dimensional real inner product space of dimension $d = \dim_{\R} E$ equipped with its standard Gaussian measure $\gamma$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textup{(Unconditional lower bound.)} We have $M_N > 0$ and $\alpha_N > 0$, and for every $N$-tuple $b : \iota \to E$ \textup{(}allowing coincident points\textup{)} in every dimension $d \ge 0$,
  \begin{equation}
    \label{eq:distortion-bound}
    \dist(b) \ge d - \frac{M_N^2}{1 - 1/N}.
  \end{equation}
  \item \textup{(Realization and optimality of the centered regular simplex.)} Whenever $N \le d + 1$, there exists a centered regular simplex $c : \iota \to E$ satisfying
  \begin{equation}
    \label{eq:simplex-cond}
    \sum_{i \in \iota} c_i = 0 \qquad \text{and} \qquad \norm{c_i - c_j}^2 = 2\alpha_N^2 \quad (\forall\, i \ne j).
  \end{equation}
  Moreover, every $c : \iota \to E$ satisfying~\eqref{eq:simplex-cond} attains
  \[
    \dist(c) = d - \frac{M_N^2}{1 - 1/N} \le \dist(b) \qquad \text{for every } b : \iota \to E.
  \]
\end{enumerate}
\end{theorem}

\begin{remark}[Geometry of the optimal simplex]
\label{rem:geom}
For any $c : \iota \to E$ satisfying~\eqref{eq:simplex-cond}, summing $\norm{c_i - c_j}^2 = \norm{c_i}^2 - 2\ip{c_i}{c_j} + \norm{c_j}^2$ over $j \in \iota$ and using $\sum_j c_j = 0$ shows that every codeword has common circumradius
\[
  \norm{c_i} = \alpha_N \sqrt{1 - \frac{1}{N}} = \frac{M_N}{\sqrt{1 - 1/N}}
\]
and pairwise edge length $\norm{c_i - c_j} = \sqrt{2}\,\alpha_N = \frac{\sqrt{2}\,N}{N-1} M_N$ for $i \ne j$.
When $N = 2$ and $d \ge 1$, $M_2 = \E[\max(Z_1, Z_2)] = \frac{1}{2}\E|Z_1 - Z_2| = 1/\sqrt{\pi}$, $\sigma_2 = 1/2$, $\alpha_2 = 2/\sqrt{\pi}$, so the optimal pair consists of antipodal points $\pm \sqrt{2/\pi}\,u$ ($\norm{u}=1$) with distortion $d - 2/\pi$.
\end{remark}

\begin{remark}[Scope regarding uniqueness at zero noise]
\label{rem:uniqueness}
Theorem~\ref{thm:main} establishes global optimality of every centered regular simplex~\eqref{eq:simplex-cond} and the dimension-uniform lower bound~\eqref{eq:distortion-bound} (sharp whenever $d \ge N - 1$) over all $N$-tuples $b \in E^\iota$, without asserting uniqueness of the optimal quantizer at zero noise ($r \to 0^+$).
As explained in Sections~\ref{sec:rigidity}--\ref{sec:limit}, every maximizer of the smoothed objective $J_r$ ($r > 0$) in ambient dimension greater than $N$ is proved to be either a centered regular simplex or collapsed to $c \equiv 0$, whereas the zero-noise rescaling limit removes an additive smoothing error bounded in $[-N, N^2]$ for $J_r$ (hence $O(r)$ after rescaling by $r$) and therefore yields the exact value bound without transferring strict uniqueness to $r = 0$.
\end{remark}

\paragraph{Relation to prior work and proof strategy.}
Following Flury~\cite{flury1990}, Tarpey~\cite{tarpey1995,tarpey1998}, and the monograph of Graf and Luschgy~\cite{graf_luschgy2000}, the optimal three-point Gaussian quantizer ($N = 3$, $d \ge 2$) was proved to be uniquely (up to orthogonal transformations) the centered equilateral triangle by Gou and Long~\cite{gou_long2026}, who attribute the general simplex question to Tarpey~\cite[\S 5.1]{tarpey1998}.
The four-point case ($N = 4$ in $\R^3$, including uniqueness) was established by Jandhyala~\cite{jandhyala2026}.
In a closely related spherical-placement setting, Mulgund~\cite{mulgund2026} and Jin, Li, Tan, and Wang~\cite{jin_li_tan_wang2026} studied Gaussian maxima and the spherical cap conjecture; the adjacent-facet comparison via the critical Borell--Brascamp--Lieb inequality~\cite{borell1975,brascamp_lieb1976} in~\cite{jin_li_tan_wang2026} motivates our singular two-axis quantile comparison (Section~\ref{sec:two-axes}), which avoids passing to a critical limit while preserving strict inequality.
Our shared-label quadratic correction (Section~\ref{sec:placement}) is inspired by the Euclidean shared-label placement cost in OpenAI's \emph{Euclidean geometry in the asymptotic spectrum of tensors}~\cite{openai2026} (Family~379, \S 5, Theorem~5.3).
Beyond standard results of real analysis and Gaussian probability provided by Mathlib (Gaussian measures, characteristic functions, independence of uncorrelated Gaussians, dominated convergence, and Fubini--Tonelli), every problem-specific ingredient used in this paper is proved below and formalized in Lean~4 (Section~\ref{sec:formalization}).

The proof proceeds in seven stages:
\begin{enumerate}[label=\arabic*.]
  \item \emph{Gaussian Pr{\'e}kopa--Leindler with Hilbert gain} (Section~\ref{sec:prekopa}): prove a strictness-preserving one-dimensional Pr{\'e}kopa--Leindler inequality via upper-tail quantile transport and tensorize it to $\gamma_E$, retaining the squared Hilbert distance gain $\frac{ab}{2}\norm{x-y}^2$.
  \item \emph{Smoothed objective, attainment, and first/second variation} (Section~\ref{sec:smoothing}): replace $\max_i s_{r,c}(x)_i$ by an explicitly differentiable smoothed maximum $\sm(s_{r,c}(x))$ corresponding to independent $\mathcal{N}(0,1)$ score noise, prove global attainment of $\max_c J_r(c)$ for every $r > 0$, and compute the first and second variations.
  \item \emph{Perpendicular variation} (Section~\ref{sec:perpendicular}): when $N < d$, choose a unit vector $e \perp \mathrm{span}\{c_i\}$; Gaussian independence converts the vertical second variation into positive semidefiniteness of an explicit $N \times N$ face matrix with diagonal $D_i = r p_i - \sum_{j \ne i} E_{ij} \ge 0$ and off-diagonal entries $E_{ij} > 0$ satisfying $E_{ij}^2 \le D_i D_j$.
  \item \emph{Quadratic-corrected two-score log-concavity} (Section~\ref{sec:placement}): combine an exact completing-the-square identity with strict log-concavity of $\Phi$ and Gaussian Pr{\'e}kopa--Leindler to establish a quadratically corrected log-concavity bound for the averaged tie density $F_{ij}(v, w)$, with strictness whenever some third codeword $c_k$ fails to lie on the perpendicular bisector of $c_i$ and $c_j$, and extract a right-derivative tangent inequality via the midpoint $z = 1/2$ without losing strictness.
  \item \emph{Singular two-axis quantile comparison} (Section~\ref{sec:two-axes}): match upper quantiles of $f(s)\,ds/s$ and $g(t)\,dt/t$ along the two reflected gap axes $F_{ij}(0, s)$ and $F_{ji}(0, t)$, obtaining $(E_{ij} - \rho_{ij}(E_{ij} - D_i))(E_{ij} - \rho_{ij}(E_{ij} - D_j)) \le E_{ij}^2$ (strict under skewness), where $\rho_{ij} = \norm{c_i - c_j}^2 / (2 + \norm{c_i - c_j}^2)$.
  \item \emph{Rigidity of smoothed maximizers} (Section~\ref{sec:rigidity}): juxtapose the two-axis bound with $E_{ij}^2 \le D_i D_j$ to rule out skewness, prove equidistance of all distinct pairs, equate cell probabilities when codewords are distinct, and conclude that every smoothed maximizer in dimension $d > N$ is centered and equidistant (possibly collapsed to $0$).
  \item \emph{Gram reduction, radial optimization, and zero-noise limit} (Section~\ref{sec:limit}): express every centered equidistant codebook via its Gram matrix as a scaled regular simplex, maximize over the radius to get $V_N^*$, rescale $r \to 0^+$ to remove the additive smoothing error bounded in $[-N, N^2]$ for $J_r$ (hence $O(r)$ after rescaling) when $N < d$, lift arbitrary dimensions via $E \hookrightarrow \R^{d+N+1}$, and realize the optimal simplex whenever $N \le d + 1$.
\end{enumerate}

\section{Gaussian Calculus and Pr{\'e}kopa--Leindler with Hilbert Gain}
\label{sec:prekopa}

Let $\gamma_1 = \mathcal{N}(0,1)$ denote the standard normal measure on $\R$, with density $\varphi(x) := (2\pi)^{-1/2} e^{-x^2/2}$ and cumulative distribution function
\[
  \Phi(x) := \int_{-x}^{\infty} \varphi(u)\,du = \int_{-\infty}^{x} \varphi(u)\,du.
\]
Clearly $0 < \varphi(x) \le 1$, $|x\,\varphi(x)| \le 1$, $\varphi'(x) = -x\,\varphi(x)$, $0 < \Phi(x) \le 1$, and $\Phi'(x) = \varphi(x)$.
For any integrable function $f$ on $(s, \infty)$, we write its upper tail as $\mathrm{tail}(f, s) := \int_s^\infty f(u)\,du$.
To carry sufficient conditions for strict inequality uniformly through derivatives and integrals, we use the following shorthand: for a proposition $P$ and real numbers $a, b$, we write
\[
  \Bound(P, a, b) \quad \Longleftrightarrow \quad \bigl(a \le b \;\text{ and }\; (P \implies a < b)\bigr).
\]
Notice that $\Bound(P, a, b)$ composes with weak inequalities on either side, positive scaling, and translation, and if $F : D \to \R$ is differentiable on an interval $D$ with $\Bound(P, 0, F'(t))$ for all $t \in D$, then $\Bound(P, F(t), F(u))$ whenever $t < u$ in $D$.

\begin{lemma}[Gap moments and strict log-concavity of $\Phi$]
\label{lem:phi-strict}
For every $x \in \R$,
\begin{equation}
  \label{eq:gap-moments}
  \int_0^\infty \varphi(x - s)\,ds = \Phi(x), \qquad
  \int_0^\infty s\,\varphi(x - s)\,ds = \varphi(x) + x\,\Phi(x) > 0.
\end{equation}
Consequently, $\log \Phi : \R \to \R$ is strictly concave.
\end{lemma}

\begin{proof}
Since $\frac{d}{ds}\bigl(-\Phi(x - s)\bigr) = \varphi(x - s)$ and $\Phi(x - s) \to 0$ as $s \to +\infty$, the first identity in~\eqref{eq:gap-moments} follows by the fundamental theorem of calculus.
Likewise, $\frac{d}{ds}\varphi(x - s) = (x - s)\varphi(x - s)$ and $\varphi(x - s) \to 0$ as $s \to +\infty$, so
\[
  -\varphi(x) = \int_0^\infty (x - s)\varphi(x - s)\,ds = x\,\Phi(x) - \int_0^\infty s\,\varphi(x - s)\,ds,
\]
giving the second identity; positivity holds because $s\,\varphi(x - s) > 0$ on $(0,\infty)$.
Finally, $(\log \Phi)'(x) = \varphi(x)/\Phi(x)$ has derivative
\[
  \frac{-x\,\varphi(x)\Phi(x) - \varphi(x)^2}{\Phi(x)^2} = -\frac{\varphi(x)\bigl(\varphi(x) + x\,\Phi(x)\bigr)}{\Phi(x)^2} < 0,
\]
so $(\log \Phi)'$ is strictly decreasing and $\log \Phi$ is strictly concave on $\R$.
\end{proof}

We next recall the one-dimensional Pr{\'e}kopa--Leindler inequality~\cite{prekopa1971,leindler1972,prekopa1973} in a form that tracks strictness via $\Bound(P, \cdot, \cdot)$.

\begin{proposition}[One-dimensional Pr{\'e}kopa--Leindler with strictness]
\label{prop:line-pl}
Let $P$ be a proposition, let $a, b \ge 0$ satisfy $a + b = 1$, and let $f, g, h : \R \to (0, \infty)$ be continuous and integrable.
Suppose that for all $x, y \in \R$,
\[
  \Bound\bigl(P,\; a \log f(x) + b \log g(y),\; \log h(ax + by)\bigr).
\]
Then
\[
  \Bound\biggl(P,\; a \log \int_{\R} f + b \log \int_{\R} g,\; \log \int_{\R} h\biggr).
\]
\end{proposition}

\begin{proof}
Set $F := \int_{\R} f > 0$, $G := \int_{\R} g > 0$, $H := \int_{\R} h > 0$, and $k := \exp(a \log F + b \log G)$.
The normalized upper-tail map $s \mapsto F^{-1}\int_s^\infty f(u)\,du$ has strictly negative derivative $-f(s)/F$ on $\R$ and maps $\R$ bijectively onto $(0,1)$, so its inverse $x : (0,1) \to \R$ satisfies $x'(t) = -F / f(x(t))$ for all $t \in (0,1)$.
Similarly, let $y : (0,1) \to \R$ satisfy $y'(t) = -G / g(y(t))$.
Put $z(t) := ax(t) + by(t)$ and $U(t) := \int_{z(t)}^\infty h(s)\,ds$.
Then $0 \le U(t) \le H$ for every $t \in (0,1)$, and
\[
  \frac{d}{dt}\bigl(U(t) - kt\bigr) = h(z(t))\biggl(a\frac{F}{f(x(t))} + b\frac{G}{g(y(t))}\biggr) - k.
\]
By convexity of $\exp$,
\[
  a\frac{F}{f(x(t))} + b\frac{G}{g(y(t))} \ge \exp\biggl(a \log \frac{F}{f(x(t))} + b \log \frac{G}{g(y(t))}\biggr).
\]
Multiplying by $h(z(t)) = \exp(\log h(z(t)))$ and applying the hypothesis at $(x(t), y(t))$ gives
\[
  \Bound\Bigl(P,\; k,\; h(z(t))\Bigl(a\frac{F}{f(x(t))} + b\frac{G}{g(y(t))}\Bigr)\Bigr),
\]
and hence $\Bound(P, 0, \frac{d}{dt}(U(t) - kt))$ for every $t \in (0,1)$.

In particular, $t \mapsto U(t) - kt$ is nondecreasing on $(0,1)$.
For any $t \in (0,1)$ and $0 < u < t$, we have $-ku \le U(u) - ku \le U(t) - kt$; letting $u \to 0^+$ yields $0 \le U(t) - kt$.
Likewise, for $t < u < 1$, we have $U(t) - kt \le U(u) - ku \le H - ku$; letting $u \to 1^-$ yields $U(t) - kt \le H - k$.
Evaluating at $t = 1/3$ and $u = 2/3$ gives
\[
  0 \le U(1/3) - \frac{k}{3}, \qquad \Bound\Bigl(P,\; U(1/3) - \frac{k}{3},\; U(2/3) - \frac{2k}{3}\Bigr), \qquad U(2/3) - \frac{2k}{3} \le H - k,
\]
whence $\Bound(P, k, H)$.
Taking logarithms yields the claim.
\end{proof}

We say that $f : X \to \R$ on a topological space $X$ is a \emph{unit weight} if $f$ is continuous and satisfies $0 < f(x) \le 1$ for all $x \in X$.
If $X$ is equipped with a Borel probability measure $\mu$, then every unit weight is $\mu$-integrable with $0 < \int_X f\,d\mu \le 1$; moreover, if $Y$ is a first-countable topological space, each $g(y, \cdot)$ is a unit weight on $X$, and $g(\cdot, x)$ is continuous for every $x \in X$, then the marginal $y \mapsto \int_X g(y, x)\,d\mu(x)$ is a unit weight on $Y$ by dominated convergence.

\begin{theorem}[Gaussian Pr{\'e}kopa--Leindler with squared Hilbert distance gain]
\label{thm:gaussian-pl}
Let $P$ be a proposition, let $a, b \ge 0$ satisfy $a + b = 1$, and let $f, g, h : E \to (0,1]$ be unit weights on a finite-dimensional real inner product space $E$.
Suppose that for all $x, y \in E$,
\begin{equation}
  \label{eq:gpl-hyp}
  \Bound\biggl(P,\; a \log f(x) + b \log g(y),\; \log h(ax + by) + \frac{ab}{2}\norm{x - y}^2\biggr).
\end{equation}
Then
\[
  \Bound\biggl(P,\; a \log \int_E f\,d\gamma + b \log \int_E g\,d\gamma,\; \log \int_E h\,d\gamma\biggr).
\]
\end{theorem}

\begin{proof}
We first treat the one-dimensional case with an arbitrary additive constant $c \in \R$: if $f, g, h : \R \to (0,1]$ are unit weights satisfying
\[
  \Bound\biggl(P,\; a \log f(x) + b \log g(y),\; \log h(ax + by) + c + \frac{ab}{2}(x - y)^2\biggr)
\]
for all $x, y \in \R$, then using the identity $(ax + by)^2 = ax^2 + by^2 - ab(x - y)^2$ and $\log \varphi(u) = \log(2\pi)^{-1/2} - u^2/2$, we obtain
\[
  \Bound\bigl(P,\; a \log(\varphi(x)f(x)) + b \log(\varphi(y)g(y)),\; \log\bigl(e^c \varphi(ax + by) h(ax + by)\bigr)\bigr).
\]
Applying Proposition~\ref{prop:line-pl} to $\varphi f$, $\varphi g$, and $e^c \varphi h$ gives
\[
  \Bound\biggl(P,\; a \log \int_{\R} f\,d\gamma_1 + b \log \int_{\R} g\,d\gamma_1,\; \log \int_{\R} h\,d\gamma_1 + c\biggr).
\]

Next, we prove by induction on $n \ge 0$ that for unit weights $f, g, h$ on $\R^n$ with product standard Gaussian measure $\gamma_1^{\otimes n}$ and any $c \in \R$, if
\[
  \Bound\biggl(P,\; a \log f(x) + b \log g(y),\; \log h(ax + by) + c + \frac{ab}{2}\sum_{m=1}^n (x_m - y_m)^2\biggr)
\]
for all $x, y \in \R^n$, then $\Bound(P, a \log \int f\,d\gamma_1^{\otimes n} + b \log \int g\,d\gamma_1^{\otimes n}, \log \int h\,d\gamma_1^{\otimes n} + c)$.
The base case $n = 0$ is immediate since $\gamma_1^{\otimes 0}$ is a point mass at $0$.
For $n + 1$, split $\R^{n+1} \cong \R \times \R^n$ as $(r, x)$ and integrate out $x \in \R^n$ first: for fixed $r, s \in \R$, the induction hypothesis with constant $c + \frac{ab}{2}(r - s)^2$ applies to the sections $f(r, \cdot)$, $g(s, \cdot)$, and $h(ar + bs, \cdot)$, producing the exact one-dimensional hypothesis for the marginals $r \mapsto \int_{\R^n} f(r, x)\,d\gamma_1^{\otimes n}(x)$, $s \mapsto \int_{\R^n} g(s, y)\,d\gamma_1^{\otimes n}(y)$, and $t \mapsto \int_{\R^n} h(t, z)\,d\gamma_1^{\otimes n}(z)$.
Applying the one-dimensional step completes the induction.

Finally, choose an orthonormal basis $(e_1, \dots, e_d)$ of $E$ and pull back along the linear isometry $T : \R^d \to E$, $T(u) = \sum_{m=1}^d u_m e_m$.
Since $\gamma = T_*(\gamma_1^{\otimes d})$ and $\norm{T(u) - T(v)}^2 = \sum_{m=1}^d (u_m - v_m)^2$, the claim follows with $c = 0$.
\end{proof}

\section{Gaussian Smoothing, Attainment, and Variational Equations}
\label{sec:smoothing}

Throughout this section, let $\iota$ be a finite nonempty index set of size $N = |\iota|$.
For $i, j \in \iota$, set $\mathrm{others}(i) := \iota \setminus \{i\}$ and $\mathrm{rest}(i, j) := \iota \setminus \{i, j\}$.
For a score vector $y \in \R^\iota$, write $\pk(y) := \max_{i \in \iota} y_i$.
Given a codebook $c : \iota \to E$, a penalty scale $r \in \R$, and $x \in E$, define the \emph{penalized score}
\begin{equation}
  \label{eq:score-def}
  s_{r,c}(x)_i := \ip{c_i}{x} - \frac{r}{2}\norm{c_i}^2 \qquad (i \in \iota),
\end{equation}
and define the unsmoothed Gaussian improvement
\begin{equation}
  \label{eq:value-def}
  \val(c) := \int_E \pk(s_{1,c}(x))\,d\gamma(x).
\end{equation}

\begin{lemma}[Distortion-to-score reduction]
\label{lem:distortion-eq}
For every codebook $c : \iota \to E$, $\int_E \norm{x}^2\,d\gamma(x) = d$ and
\[
  \dist(c) = d - 2\,\val(c).
\]
\end{lemma}

\begin{proof}
Expanding in an orthonormal basis $(e_1, \dots, e_d)$ of $E$ gives
\[
  \int_E \norm{x}^2\,d\gamma(x) = \sum_{m=1}^d \int_E \ip{e_m}{x}^2\,d\gamma(x) = d.
\]
For every $x \in E$ and $i \in \iota$, $\norm{x - c_i}^2 = \norm{x}^2 - 2 s_{1,c}(x)_i$, so $\min_i \norm{x - c_i}^2 = \norm{x}^2 - 2\,\pk(s_{1,c}(x))$.
Integrating against $\gamma$ yields $\dist(c) = d - 2\val(c)$.
\end{proof}

\subsection{The smoothed maximum and its derivatives}

For any subset $S \subseteq \iota$, $y \in \R^\iota$, and $t \in \R$, define the \emph{wall function}
\[
  \wall_S(y, t) := \prod_{k \in S} \Phi(t - y_k), \qquad
  \partial_k \wall_S(y, t) := \varphi(t - y_k)\,\wall_{S \setminus \{k\}}(y, t).
\]
(Here $\partial_k \wall_S(y, t)$ denotes the $k$-th summand of $\frac{\partial}{\partial t}\wall_S(y, t)$ for $k \in S$, not $\frac{\partial}{\partial y_k}\wall_S(y, t)$, which has the opposite sign for $k \in S$ and vanishes for $k \notin S$.)
For $i, j \in \iota$ and offsets $v, w \in \R$, define the \emph{winning probability}, \emph{offset tie integrand}, \emph{offset tie density}, and \emph{tie density} by
\begin{align*}
  \win_i(y) &:= \int_{\R} \wall_{\mathrm{others}(i)}(y, u + y_i)\,d\gamma_1(u), \\
  \fac_{ij}(y; v, w, u) &:= \varphi\bigl(u + y_i + v - (y_j + w)\bigr)\,\wall_{\mathrm{rest}(i,j)}(y, u + y_i + v), \\
  \jnt_{ij}(y; v, w) &:= \int_{\R} \fac_{ij}(y; v, w, u)\,d\gamma_1(u), \\
  \tie_{ij}(y) &:= \jnt_{ij}(y; 0, 0).
\end{align*}
All of $\wall_S$, $\win_i$, $\fac_{ij}$, $\jnt_{ij}$, and $\tie_{ij}$ are unit weights (continuous and valued in $(0,1]$).
Changing variables $t = u + y_i + v$ in the Gaussian integral $\int \cdots d\gamma_1(u) = \int \varphi(u)\cdots du$ gives the symmetric representation
\begin{equation}
  \label{eq:joint-formula}
  \jnt_{ij}(y; v, w) = \int_{\R} \varphi\bigl(t - (y_i + v)\bigr)\,\varphi\bigl(t - (y_j + w)\bigr)\,\wall_{\mathrm{rest}(i,j)}(y, t)\,dt,
\end{equation}
from which $\jnt_{ij}(y; v, w) = \jnt_{ji}(y; w, v)$ and $\tie_{ij}(y) = \tie_{ji}(y)$ are immediate.
Similarly, $\win_i(y) = \int_{\R} \partial_i \wall_\iota(y, t)\,dt$.
Since $\frac{d}{dt}\wall_\iota(y, t) = \sum_{i \in \iota} \partial_i \wall_\iota(y, t)$ with limits $0$ at $-\infty$ and $1$ at $+\infty$, we have the partition of unity
\begin{equation}
  \label{eq:win-sum}
  \sum_{i \in \iota} \win_i(y) = 1 \qquad (\forall\, y \in \R^\iota).
\end{equation}
Moreover, Gaussian integration by parts $\int_{\R} g'(u)\,d\gamma_1(u) = \int_{\R} u\,g(u)\,d\gamma_1(u)$ (valid for any unit weight $g$ with continuous bounded derivative $g'$) applied to $g(u) = \wall_{\mathrm{others}(i)}(y, u + y_i)$ yields
\begin{equation}
  \label{eq:win-moment}
  \int_{\R} u\,\wall_{\mathrm{others}(i)}(y, u + y_i)\,d\gamma_1(u) = \sum_{k \in \mathrm{others}(i)} \tie_{ik}(y).
\end{equation}

We now define the \emph{smoothed maximum} $\sm : \R^\iota \to \R$ by
\begin{equation}
  \label{eq:smooth-def}
  \begin{aligned}
  \sm(y) &:= \sum_{i \in \iota} \biggl(y_i\,\win_i(y) + \int_{\R} u\,\wall_{\mathrm{others}(i)}(y, u + y_i)\,d\gamma_1(u)\biggr) \\
  &\phantom{:}= \sum_{i \in \iota} \biggl(y_i\,\win_i(y) + \sum_{k \in \mathrm{others}(i)} \tie_{ik}(y)\biggr).
  \end{aligned}
\end{equation}
Probabilistically, if $Z_1, \dots, Z_N$ are i.i.d.\ $\mathcal{N}(0,1)$ random variables, then conditioning on $Z_i = u$ and using that ties have probability zero yields $\win_i(y) = \mathbb{P}(y_i + Z_i = \max_k (y_k + Z_k))$ and $\sm(y) = \sum_i \E[(y_i + Z_i)\,\mathbf{1}_{\{y_i + Z_i = \max_k(y_k + Z_k)\}}] = \E[\max_{i \in \iota} (y_i + Z_i)]$.
This probabilistic interpretation is an expository remark (not formalized as a separate Lean declaration); all analytic properties below follow directly from the one-dimensional integral formula~\eqref{eq:smooth-def}.

\begin{proposition}[Derivatives, bounds, and monotonicity of $\sm$]
\label{prop:smooth-props}
Let $y : \R \to \R^\iota$ be differentiable with continuous derivative $v = y' : \R \to \R^\iota$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every $i \in \iota$ and $z \in \R$,
  \[
    \frac{d}{dt}\Big|_{t=z} \win_i(y(t)) = \sum_{k \in \mathrm{others}(i)} (v_i(z) - v_k(z))\,\tie_{ik}(y(z)).
  \]
  \item For every $z \in \R$,
  \[
    \frac{d}{dt}\Big|_{t=z} \sm(y(t)) = \sum_{i \in \iota} v_i(z)\,\win_i(y(z)).
  \]
  \item For every $y \in \R^\iota$,
  \begin{equation}
    \label{eq:smooth-sandwich-pt}
    \pk(y) - N \le \sm(y) \le \pk(y) + N^2.
  \end{equation}
  \item If $y_i \le z_i$ for all $i \in \iota$, then $\sm(y) \le \sm(z)$.
  Moreover, if $y \le z$ componentwise, $y_i \le -1$, $z_i = 0$, and $z_j \le K$ for all $j \in \iota$, then
  \begin{equation}
    \label{eq:smooth-gain}
    \sm(z) - \sm(y) \ge \win_i\bigl(K^{(i \leftarrow -1)}\bigr),
  \end{equation}
  where $K^{(i \leftarrow -1)} \in \R^\iota$ has entry $-1$ at coordinate $i$ and $K$ at all $j \ne i$.
\end{enumerate}
\end{proposition}

\begin{proof}
For any $w \in L^1(\gamma_1)$, define $\mathrm{test}_w(y, i) := \int_{\R} w(u)\,\wall_{\mathrm{others}(i)}(y, u + y_i)\,d\gamma_1(u)$ and $\mathrm{seam}_w(y, i, k) := \int_{\R} w(u)\,\partial_k \wall_{\mathrm{others}(i)}(y, u + y_i)\,d\gamma_1(u)$.
Differentiation under the integral sign (justified locally on $[z-1, z+1]$ since $v$ is continuous and $|\partial_k \wall| \le 1$) gives
\[
  \frac{d}{dt}\Big|_{t=z} \mathrm{test}_w(y(t), i) = \sum_{k \in \mathrm{others}(i)} (v_i(z) - v_k(z))\,\mathrm{seam}_w(y(z), i, k).
\]
Taking $w \equiv 1$ gives~(i).
For~(ii), take $w(u) = u$ and differentiate each summand $y_i(t)\win_i(y(t)) + \mathrm{test}_{\mathrm{id}}(y(t), i)$:
\begin{align*}
  \frac{d}{dt}\Big|_{t=z} \sm(y(t))
  &= \sum_{i \in \iota} v_i(z)\,\win_i(y(z)) \\
  &\quad + \sum_{i \in \iota} \sum_{j \in \mathrm{others}(i)} (v_i(z) - v_j(z))\bigl(y_i(z)\tie_{ij}(y(z)) + \mathrm{seam}_{\mathrm{id}}(y(z), i, j)\bigr).
\end{align*}
Changing variables $t = u + y_i$ shows that
\[
  y_i \tie_{ij}(y) + \mathrm{seam}_{\mathrm{id}}(y, i, j) = \int_{\R} t\,\varphi(t - y_i)\varphi(t - y_j)\,\wall_{\mathrm{rest}(i,j)}(y, t)\,dt,
\]
which is symmetric in $i$ and $j$.
Hence the double sum is antisymmetric in $(i, j)$ and vanishes identically, proving~(ii).

For~(iii), the upper bound follows directly from~\eqref{eq:smooth-def}, \eqref{eq:win-sum}, and $0 < \tie_{ik}(y) \le 1$:
\[
  \sm(y) \le \sum_{i \in \iota} \bigl(\pk(y)\win_i(y) + N\bigr) = \pk(y) + N^2.
\]
For the lower bound, fix $j \in \iota$ attaining $\pk(y) = y_j$.
We claim that for every $i \in \iota$,
\[
  y_j\,\win_i(y) - 1 \le y_i\,\win_i(y) + \mathrm{test}_{\mathrm{id}}(y, i).
\]
When $i = j$ this is immediate because $\mathrm{test}_{\mathrm{id}}(y, i) = \sum_{k \ne i}\tie_{ik}(y) \ge 0$.
When $i \ne j$, Lemma~\ref{lem:phi-strict} gives $\varphi(u + y_i - y_j) + (u + y_i - y_j)\Phi(u + y_i - y_j) > 0$ for every $u \in \R$.
Multiplying by $\wall_{\mathrm{rest}(i,j)}(y, u + y_i) > 0$ and integrating against $d\gamma_1(u)$ gives
\[
  \tie_{ij}(y) + \mathrm{test}_{\mathrm{id}}(y, i) + (y_i - y_j)\win_i(y) \ge 0.
\]
Since $\tie_{ij}(y) \le 1$, the claim follows.
Summing over $i \in \iota$ and using~\eqref{eq:win-sum} yields $\pk(y) - N \le \sm(y)$.

For~(iv), applying the mean value theorem to $t \mapsto \sm(y + t(z - y))$ via~(ii) yields $\tau \in (0,1)$ with $\sm(z) - \sm(y) = \sum_i (z_i - y_i)\win_i(y + \tau(z - y)) \ge 0$ whenever $y \le z$.
Under the stronger assumptions for~\eqref{eq:smooth-gain}, let $w$ agree with $z$ except at $w_i = -1$.
Then $y \le w$, so $\sm(z) - \sm(y) \ge \sm(z) - \sm(w) = \win_i(w + \tau(z - w))$ for some $\tau \in (0,1)$.
For every $k \ne i$, we have $(w + \tau(z - w))_i = -1 + \tau \ge -1$ and $(w + \tau(z - w))_k = z_k \le K$, so monotonicity of $\Phi$ gives $\win_i(w + \tau(z - w)) \ge \win_i(K^{(i \leftarrow -1)})$.
\end{proof}

\subsection{The smoothed objective and existence of global maximizers}

For $r > 0$ and $c : \iota \to E$, define the \emph{smoothed Gaussian objective}
\begin{equation}
  \label{eq:objective-def}
  J_r(c) := \int_E \sm\bigl(s_{r,c}(x)\bigr)\,d\gamma(x).
\end{equation}
Under the probabilistic interpretation of $\sm$, rescaling $c = b / r$ gives
\[
  r\,J_r(b/r) = \E\biggl[\max_{i \in \iota}\Bigl(\ip{b_i}{X} - \frac{1}{2}\norm{b_i}^2 + r Z_i\Bigr)\biggr]
\]
for $X \sim \gamma$ independent of i.i.d.\ $Z_i \sim \mathcal{N}(0,1)$, so $r > 0$ acts as the quadratic penalty scale in $J_r$ and as the additive score-noise standard deviation after rescaling (see Section~\ref{sec:limit}).
Since $|s_{r,c}(x)_i| \le \norm{c}_\infty \norm{x} + \frac{|r|}{2}\norm{c}_\infty^2$, where $\norm{c}_\infty := \max_i \norm{c_i}$, the sandwich bound~\eqref{eq:smooth-sandwich-pt} shows that both $\pk(s_{r,c}(\cdot))$ and $\sm(s_{r,c}(\cdot))$ are $\gamma$-integrable and that $c \mapsto J_r(c)$ is continuous on $E^\iota$ by dominated convergence.
Moreover, completing the square gives the uniform pointwise upper bound
\begin{equation}
  \label{eq:score-bound}
  s_{r,c}(x)_i = \ip{c_i}{x} - \frac{r}{2}\norm{c_i}^2 \le \frac{\norm{x}^2}{2r} \qquad (\forall\, r > 0,\; c \in E^\iota,\; x \in E,\; i \in \iota).
\end{equation}

\begin{proposition}[Global attainment for the smoothed objective]
\label{prop:attainment}
For every $r > 0$, there exists $c^* \in E^\iota$ such that $J_r(b) \le J_r(c^*)$ for all $b \in E^\iota$.
\end{proposition}

\begin{proof}
For $i \in \iota$ and $x \in E$, define $\mathrm{bonus}_{r,i}(x) := \win_i\bigl((\norm{x}^2/(2r))^{(i \leftarrow -1)}\bigr)$, which is a unit weight on $E$ and hence has strictly positive Gaussian mean $\int_E \mathrm{bonus}_{r,i}\,d\gamma > 0$.
For $M > 0$, define
\[
  g_{r,M,i}(x) :=
  \begin{cases}
    \mathrm{bonus}_{r,i}(x) & \text{if } \norm{x} \le M, \\
    -\bigl(\frac{\norm{x}^2}{2r} + N^2 + N\bigr) & \text{if } \norm{x} > M.
  \end{cases}
\]
Because $|g_{r,M,i}(x)| \le 1 + \frac{\norm{x}^2}{2r} + N^2 + N \in L^1(\gamma)$ and $g_{r,M,i}(x) \to \mathrm{bonus}_{r,i}(x)$ pointwise as $M \to \infty$, dominated convergence provides $M > 0$ such that $\int_E g_{r,M,i}\,d\gamma > 0$ for every $i \in \iota$.

Set $R := 1 + \frac{2(M + 1)}{r} > 0$.
Since $E^\iota$ is finite-dimensional and $J_r$ is continuous, $J_r$ attains a maximum on the compact closed ball $\overline{B}(0, R) = \{c \in E^\iota : \forall k,\; \norm{c_k} \le R\}$ at some $c^*$.
We claim that $J_r(b) \le J_r(c^*)$ for every $b \in E^\iota$.
If $b \in \overline{B}(0, R)$ this holds by definition.
Otherwise, choose $i \in \iota$ with $\norm{b_i} > R$, and define $b' \in \overline{B}(0, R)$ by setting $b'_k := b_k$ when $\norm{b_k} \le R$ and $b'_k := 0$ when $\norm{b_k} > R$.
Whenever $\norm{x} \le M$ and $\norm{b_k} > R$, the choice of $R$ gives $\norm{b_k} > 1$ and $\frac{r}{2}\norm{b_k} > M + 1$, while Cauchy--Schwarz gives $\ip{b_k}{x} \le \norm{b_k} M$, so
\[
  s_{r,b}(x)_k \le \norm{b_k}\Bigl(M - \frac{r}{2}\norm{b_k}\Bigr) \le -\norm{b_k} \le -1 < 0 = s_{r,b'}(x)_k.
\]
Hence on $\{\norm{x} \le M\}$ we have $s_{r,b}(x) \le s_{r,b'}(x)$ componentwise, $s_{r,b}(x)_i \le -1$, $s_{r,b'}(x)_i = 0$, and $s_{r,b'}(x)_k \le \norm{x}^2/(2r)$ by~\eqref{eq:score-bound}, so Proposition~\ref{prop:smooth-props}(iv) gives
\[
  \sm(s_{r,b'}(x)) - \sm(s_{r,b}(x)) \ge \mathrm{bonus}_{r,i}(x) = g_{r,M,i}(x).
\]
When $\norm{x} > M$, using $\pk(s_{r,b'}(x)) \ge s_{r,b'}(x)_i = 0$, \eqref{eq:smooth-sandwich-pt}, and~\eqref{eq:score-bound} gives
\[
  \sm(s_{r,b'}(x)) - \sm(s_{r,b}(x)) \ge -N - \Bigl(\frac{\norm{x}^2}{2r} + N^2\Bigr) = g_{r,M,i}(x).
\]
Integrating against $\gamma$ yields $J_r(b') - J_r(b) \ge \int_E g_{r,M,i}\,d\gamma > 0$, whence $J_r(b) < J_r(b') \le J_r(c^*)$.
\end{proof}

\subsection{First and second variation}

For a codebook $c \in E^\iota$ and penalty scale $r \in \R$, define the averaged cell probabilities, face tie densities, vertex degrees, diagonal entries, and score excesses by
\begin{align}
  \label{eq:avg-defs}
  p_i &:= \int_E \win_i(s_{r,c}(x))\,d\gamma(x), &
  E_{ij} &:= \int_E \tie_{ij}(s_{r,c}(x))\,d\gamma(x), \\
  \label{eq:diag-excess-defs}
  \deg_i &:= \sum_{k \in \mathrm{others}(i)} E_{ik}, &
  D_i &:= r p_i - \deg_i, \\
  \label{eq:excess-def}
  \mathrm{excess}_{ij} &:= \int_E \bigl(s_{r,c}(x)_i - s_{r,c}(x)_j\bigr)\,\win_i(s_{r,c}(x))\,d\gamma(x).
\end{align}
Note that $p_i > 0$, $E_{ij} = E_{ji} > 0$, and all integrals are finite since $\norm{x} \in L^2(\gamma)$.

Given a perturbation $h \in E^\iota$, set $c(t) := c + t h$ and
\[
  v_i(t, x) := \frac{d}{dt} s_{r,c(t)}(x)_i = \ip{h_i}{x} - r\ip{c_i}{h_i} - t r \norm{h_i}^2.
\]
Then $|v_i(t, x)| \le \norm{h_i}\norm{x} + |r\ip{c_i}{h_i}| + |r|\norm{h_i}^2 \in L^2(\gamma)$ uniformly on $|t| \le 1$.
Differentiating~\eqref{eq:objective-def} twice under the integral sign via Proposition~\ref{prop:smooth-props}(i)--(ii) yields
\begin{equation}
  \label{eq:first-var}
  \frac{d}{dt} J_r(c + t h) = \sum_{i \in \iota} \int_E v_i(t, x)\,\win_i(s_{r,c(t)}(x))\,d\gamma(x),
\end{equation}
and at $t = 0$ the second derivative equals $\sum_{i \in \iota} \int_E A_{r,c,h}(i, x)\,d\gamma(x)$, where
\begin{equation}
  \label{eq:accel-def}
  A_{r,c,h}(i, x) := -r\norm{h_i}^2 \win_i(s_{r,c}(x)) + \sum_{j \in \mathrm{others}(i)} v_i(0,x)\bigl(v_i(0,x) - v_j(0,x)\bigr)\,\tie_{ij}(s_{r,c}(x)).
\end{equation}
(Here the corresponding second-derivative integrand at time $t$, obtained by replacing $c$ with $c(t) = c + th$ and $v_i(0, x)$ with $v_i(t, x)$ in~\eqref{eq:accel-def}, is dominated uniformly for $|t| \le 1$ by an integrable quadratic function $C(1 + \norm{x}^2)$ since $L^2(\gamma)$ products lie in $L^1(\gamma)$.)

\begin{proposition}[First- and second-order optimality conditions]
\label{prop:first-second}
Let $r > 0$ and let $c \in E^\iota$ be a global maximizer of $J_r$.
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textup{(Centroid identity.)} For every $i \in \iota$ and $u \in E$,
  \[
    \int_E \bigl(\ip{u}{x} - r\ip{c_i}{u}\bigr)\,\win_i(s_{r,c}(x))\,d\gamma(x) = 0.
  \]
  \item \textup{(Weighted center.)} $\sum_{i \in \iota} p_i c_i = 0$.
  \item \textup{(Excess identity.)} For all $i, j \in \iota$,
  \begin{equation}
    \label{eq:excess-id}
    \mathrm{excess}_{ij} = \frac{r}{2} p_i \norm{c_i - c_j}^2.
  \end{equation}
  \item \textup{(Second variation.)} For every $h \in E^\iota$,
  \[
    \sum_{i \in \iota} \int_E A_{r,c,h}(i, x)\,d\gamma(x) \le 0.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
Because $t \mapsto J_r(c + t h)$ attains a global maximum at $t = 0$, its first derivative vanishes and its second derivative is nonpositive at $t = 0$, immediately giving~(iv).
Taking $h_k = u$ for $k = i$ and $h_k = 0$ for $k \ne i$ in~\eqref{eq:first-var} at $t = 0$ gives~(i).
For~(ii), summing~(i) over $i \in \iota$ and using~\eqref{eq:win-sum} together with $\int_E \ip{u}{x}\,d\gamma(x) = 0$ yields $r\ip{\sum_i p_i c_i}{u} = 0$ for every $u \in E$; since $r > 0$, taking $u = \sum_i p_i c_i$ gives $\sum_i p_i c_i = 0$.
For~(iii), substitute $u = c_i - c_j$ into~(i) and use the algebraic identity
\[
  \ip{c_i - c_j}{x} - r\ip{c_i}{c_i - c_j} = s_{r,c}(x)_i - s_{r,c}(x)_j - \frac{r}{2}\norm{c_i - c_j}^2.
\]
Integrating against $\win_i(s_{r,c}(x))\,d\gamma(x)$ yields $\mathrm{excess}_{ij} - \frac{r}{2}p_i\norm{c_i - c_j}^2 = 0$.
\end{proof}

\section{Perpendicular Variation and the Face Matrix}
\label{sec:perpendicular}

When the ambient dimension strictly exceeds the number of codewords ($N < d$), there is an unused direction orthogonal to all codewords.
Varying along this direction decouples the Gaussian perturbation from all scores and produces an explicit quadratic form in the face matrix.

\begin{definition}[Stability conditions]
\label{def:stable}
For $r \in \R$ and $c \in E^\iota$, we say that $c$ is \emph{$r$-stable} if:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\mathrm{excess}_{ij} = \frac{r}{2} p_i \norm{c_i - c_j}^2$ for all $i, j \in \iota$;
  \item $D_i \ge 0$ for all $i \in \iota$;
  \item $E_{ij}^2 \le D_i D_j$ for all $i \ne j$ in $\iota$.
\end{enumerate}
\end{definition}

\begin{proposition}[Positive semidefiniteness of the face matrix]
\label{prop:psd-face}
Suppose $N < d = \dim_{\R} E$, let $r > 0$, and let $c \in E^\iota$ be a global maximizer of $J_r$.
Then for every vector $a \in \R^\iota$,
\begin{equation}
  \label{eq:psd-quad}
  \sum_{i \in \iota} a_i \biggl(D_i a_i + \sum_{j \in \mathrm{others}(i)} E_{ij} a_j\biggr) \ge 0.
\end{equation}
In particular, $c$ is $r$-stable.
\end{proposition}

\begin{proof}
Since $\dim_{\R} \mathrm{span}\{c_i : i \in \iota\} \le N < d$, the orthogonal complement of $\mathrm{span}\{c_i : i \in \iota\}$ is nontrivial, so there exists a unit vector $e \in E$ with $\norm{e} = 1$ and $\ip{c_i}{e} = 0$ for all $i \in \iota$.
Under $\gamma$, the Gaussian random variable $\ip{e}{X}$ has zero covariance with every $\ip{c_i}{X}$ and is therefore independent of the vector $(\ip{c_i}{X})_{i \in \iota}$, hence independent of $\tie_{ij}(s_{r,c}(X))$.
Since $\int_E \ip{e}{x}^2\,d\gamma(x) = \norm{e}^2 = 1$, independence yields
\[
  \int_E \ip{e}{x}^2\,\tie_{ij}(s_{r,c}(x))\,d\gamma(x) = E_{ij} \qquad (\forall\, i, j \in \iota).
\]

Now set $h_i := a_i e$ in~\eqref{eq:accel-def}.
Because $\ip{c_i}{h_i} = 0$, $\norm{h_i}^2 = a_i^2$, and $v_i(0, x) = a_i \ip{e}{x}$, we obtain
\[
  A_{r,c,h}(i, x) = -r a_i^2 \win_i(s_{r,c}(x)) + \sum_{j \in \mathrm{others}(i)} a_i(a_i - a_j)\ip{e}{x}^2 \tie_{ij}(s_{r,c}(x)).
\]
Integrating against $\gamma$ and recalling $D_i = r p_i - \sum_{j \ne i} E_{ij}$ gives
\[
  \int_E A_{r,c,h}(i, x)\,d\gamma(x) = -r p_i a_i^2 + \sum_{j \in \mathrm{others}(i)} a_i(a_i - a_j) E_{ij}
  = -a_i \biggl(D_i a_i + \sum_{j \in \mathrm{others}(i)} E_{ij} a_j\biggr).
\]
Summing over $i \in \iota$ and applying Proposition~\ref{prop:first-second}(iv) yields~\eqref{eq:psd-quad}.

To verify $r$-stability, condition~(i) is Proposition~\ref{prop:first-second}(iii), and testing~\eqref{eq:psd-quad} on the basis vector $a_k = \delta_{ki}$ gives $D_i \ge 0$, which is~(ii).
For~(iii), fix $i \ne j$ and test~\eqref{eq:psd-quad} on $a = \alpha e_i + \beta e_j$, using $E_{ij} = E_{ji}$:
\[
  Q(\alpha, \beta) := D_i \alpha^2 + 2 E_{ij}\alpha\beta + D_j \beta^2 \ge 0 \qquad (\forall\, \alpha, \beta \in \R).
\]
Setting $(\alpha, \beta) = (1, -1)$ gives $D_i + D_j \ge 2 E_{ij} > 0$.
Evaluating $Q(E_{ij}, -D_i) = D_i(D_i D_j - E_{ij}^2) \ge 0$ and $Q(-D_j, E_{ij}) = D_j(D_i D_j - E_{ij}^2) \ge 0$ and adding the two inequalities gives $(D_i + D_j)(D_i D_j - E_{ij}^2) \ge 0$.
Dividing by $D_i + D_j > 0$ yields $E_{ij}^2 \le D_i D_j$.
\end{proof}

\section{Quadratic-Corrected Shared-Label Log-Concavity}
\label{sec:placement}

For a codebook $c \in E^\iota$ and indices $i, j \in \iota$, define the \emph{width}, \emph{rate}, and \emph{skewness} predicate by
\begin{equation}
  \label{eq:width-rate-skew}
  W_{ij} := 2 + \norm{c_i - c_j}^2, \qquad
  \rho_{ij} := 1 - \frac{2}{W_{ij}} = \frac{\norm{c_i - c_j}^2}{2 + \norm{c_i - c_j}^2},
\end{equation}
and
\begin{equation}
  \label{eq:skew-def}
  \Skew(c, i, j) \quad :\Longleftrightarrow \quad \exists\, k \in \mathrm{rest}(i, j),\quad 2\ip{c_i - c_k}{c_i - c_j} \ne \norm{c_i - c_j}^2.
\end{equation}
Note that $W_{ij} = W_{ji} \ge 2$, $\rho_{ij} = \rho_{ji} \in [0, 1)$, and $\Skew(c, i, j) \iff \Skew(c, j, i)$ because $c_j - c_k = (c_i - c_k) - (c_i - c_j)$ implies
\[
  2\ip{c_j - c_k}{c_j - c_i} - \norm{c_j - c_i}^2 = -\bigl(2\ip{c_i - c_k}{c_i - c_j} - \norm{c_i - c_j}^2\bigr).
\]
Geometrically, since $\norm{c_j - c_k}^2 = \norm{c_i - c_k}^2 - 2\ip{c_i - c_k}{c_i - c_j} + \norm{c_i - c_j}^2$, the condition $\neg\Skew(c, i, j)$ states precisely that every other codeword $c_k$ ($k \notin \{i, j\}$) is equidistant from $c_i$ and $c_j$.

The following elementary identity supplies the quadratic gain for moving two score labels simultaneously.

\begin{lemma}[Shared-label wire bound]
\label{lem:wire-bound}
Let $q, \delta \in E$, let $s, t > 0$, and let $u, v \in \R$ satisfy $v = u + \ip{\delta}{q} - s - t$.
Then
\begin{equation}
  \label{eq:wire-bound}
  \frac{4st}{2 + \norm{\delta}^2} \le \norm{q}^2 + u^2 + v^2.
\end{equation}
Moreover, if equality holds in~\eqref{eq:wire-bound}, then for every $e \in E$ satisfying $u + \ip{e}{q} - t = 0$, we have $2\ip{e}{\delta} = \norm{\delta}^2$.
\end{lemma}

\begin{proof}
Set $w := (s + t)/(2 + \norm{\delta}^2) > 0$.
Direct expansion using $v = u + \ip{\delta}{q} - s - t$ verifies the exact identity
\[
  \norm{q}^2 + u^2 + v^2 - \frac{4st}{2 + \norm{\delta}^2}
  = \norm{q - w \delta}^2 + (u - w)^2 + (v + w)^2 + \frac{(s - t)^2}{2 + \norm{\delta}^2} \ge 0.
\]
If equality holds, all four nonnegative terms vanish, giving $q = w \delta$, $u = w$, and $s = t$, so $2t = s + t = w(2 + \norm{\delta}^2)$.
Substituting $q = w \delta$ and $u = w$ into $u + \ip{e}{q} - t = 0$ yields $w\bigl(1 + \ip{e}{\delta}\bigr) = \frac{w}{2}(2 + \norm{\delta}^2)$; cancelling $w > 0$ gives $2\ip{e}{\delta} = \norm{\delta}^2$.
\end{proof}

For fixed $r \in \R$, $c \in E^\iota$, and $i, j \in \iota$, define the \emph{averaged tie density}
\begin{equation}
  \label{eq:face-def}
  F_{ij}(v, w) := \int_E \jnt_{ij}\bigl(s_{r,c}(x); v, w\bigr)\,d\gamma(x) \qquad (v, w \in \R).
\end{equation}
Clearly $F_{ij}(v, w) > 0$, $F_{ij}(v, w) = F_{ji}(w, v)$, and $F_{ij}(0, 0) = E_{ij}$.

\begin{theorem}[Quadratic-corrected log-concavity of $F_{ij}$]
\label{thm:face-mix}
Let $a, b > 0$ satisfy $a + b = 1$, let $s, t > 0$, and let $r, l \in \R$.
Then for every $c \in E^\iota$ and $i, j \in \iota$,
\begin{equation}
  \label{eq:face-mix}
  \Bound\biggl(\Skew(c, i, j),\; a \log F_{ij}(0, l + s) + b \log F_{ij}(t, l),\; \log F_{ij}(bt, l + as) - \frac{2ab\,st}{W_{ij}}\biggr).
\end{equation}
\end{theorem}

\begin{proof}
Fix $x, y \in E$ and $u, v \in \R$, and set
\[
  X := u + s_{r,c}(x)_i, \qquad Y := v + s_{r,c}(y)_i + t, \qquad Z := (au + bv) + s_{r,c}(ax + by)_i + bt.
\]
Because $x \mapsto s_{r,c}(x)_k$ is affine, $Z - s_{r,c}(ax + by)_k = a(X - s_{r,c}(x)_k) + b(Y - s_{r,c}(y)_k)$ for every $k \in \iota$.
By strict log-concavity of $\Phi$ (Lemma~\ref{lem:phi-strict}) summed over $k \in R := \mathrm{rest}(i, j)$,
\begin{equation}
  \label{eq:wall-mix}
  \Bound\Bigl(Q,\; a \log \wall_R(s_{r,c}(x), X) + b \log \wall_R(s_{r,c}(y), Y),\; \log \wall_R(s_{r,c}(ax + by), Z)\Bigr),
\end{equation}
where $Q$ is the proposition that there exists $k \in \mathrm{rest}(i,j)$ with $X - s_{r,c}(x)_k \ne Y - s_{r,c}(y)_k$.

Now put $A := X - (s_{r,c}(x)_j + l + s)$ and $B := Y - (s_{r,c}(y)_j + l)$, so that $Z - (s_{r,c}(ax + by)_j + l + as) = aA + bB$ and
\[
  A - B = (u - v) + \ip{c_i - c_j}{x - y} - s - t.
\]
Lemma~\ref{lem:wire-bound} applied to $q = x - y$, $\delta = c_i - c_j$, and the scalars $u - v$ and $A - B$ gives
\begin{equation}
  \label{eq:wire-app}
  \frac{4st}{W_{ij}} \le \norm{x - y}^2 + (u - v)^2 + (A - B)^2.
\end{equation}
Moreover, if equality holds in~\eqref{eq:wire-app} and $\Skew(c, i, j)$ holds via some $k \in \mathrm{rest}(i,j)$, then $X - s_{r,c}(x)_k \ne Y - s_{r,c}(y)_k$; indeed, equality $X - s_{r,c}(x)_k = Y - s_{r,c}(y)_k$ rearranges to $(u - v) + \ip{c_i - c_k}{x - y} - t = 0$, which by Lemma~\ref{lem:wire-bound} forces $2\ip{c_i - c_k}{c_i - c_j} = \norm{c_i - c_j}^2$, contradicting the choice of $k$.

Recalling $\log \varphi(aA + bB) = a\log \varphi(A) + b\log \varphi(B) + \frac{ab}{2}(A - B)^2$ and adding~\eqref{eq:wall-mix} to $\frac{ab}{2}$ times~\eqref{eq:wire-app} (noting that if~\eqref{eq:wire-app} is strict we get strictness immediately, while if it is an equality then $\Skew(c,i,j) \implies Q$ makes~\eqref{eq:wall-mix} strict), we obtain for $\fac_{ij}$:
\begin{align*}
  \Bound\Bigl(\Skew(c,i,j),\;& a \log \fac_{ij}(s_{r,c}(x); 0, l+s, u) + b \log \fac_{ij}(s_{r,c}(y); t, l, v), \\
  & \log \fac_{ij}(s_{r,c}(ax+by); bt, l+as, au+bv) \\
  &\quad + \frac{ab}{2}\norm{x-y}^2 - \frac{2ab\,st}{W_{ij}} + \frac{ab}{2}(u-v)^2\Bigr).
\end{align*}
For fixed $x, y \in E$, applying the one-dimensional step of Theorem~\ref{thm:gaussian-pl} in $u, v \in \R$ (with quadratic gain $\frac{ab}{2}(u - v)^2$ and constant shift $\frac{ab}{2}\norm{x-y}^2 - \frac{2ab\,st}{W_{ij}}$) yields the corresponding bound for $\jnt_{ij}$ with gain $\frac{ab}{2}\norm{x-y}^2$ and shift $-\frac{2ab\,st}{W_{ij}}$.
Absorbing the factor $\exp(-2ab\,st/W_{ij}) \in (0, 1]$ into the target unit weight and applying Theorem~\ref{thm:gaussian-pl} on $E$ gives~\eqref{eq:face-mix}.
\end{proof}

To pass from~\eqref{eq:face-mix} to a differential inequality at the boundary without losing strictness in the limit, we split the segment $[0,1]$ at its midpoint $z = 1/2$.

\begin{corollary}[Midpoint tangent inequality]
\label{cor:face-tangent}
Let $s, t > 0$, $r \in \R$, $c \in E^\iota$, and $i, j \in \iota$.
Suppose the map $z \mapsto F_{ij}(zt, s - zs)$ has derivative $D$ at $z = 0$.
Then
\begin{equation}
  \label{eq:face-tangent}
  \Bound\biggl(\Skew(c, i, j),\; \log F_{ij}(t, 0) - \log F_{ij}(0, s),\; \frac{D}{F_{ij}(0, s)} - \frac{2st}{W_{ij}}\biggr).
\end{equation}
\end{corollary}

\begin{proof}
Set $f(z) := \log F_{ij}(zt, s - zs)$ and $w := 2st/W_{ij}$, so $f'(0) = D / F_{ij}(0, s)$.
For every $z \in (0, 1/2)$, applying the weak inequality of Theorem~\ref{thm:face-mix} with weights $a = 1 - 2z$, $b = 2z$, steps $s/2, t/2$, and shift $l = s/2$ gives
\[
  (1 - 2z) f(0) + 2z f(1/2) \le f(z) - 2z(1 - 2z)\frac{w}{4},
\]
which rearranges to
\[
  2\bigl(f(1/2) - f(0)\bigr) + (1 - 2z)\frac{w}{2} \le \frac{f(z) - f(0)}{z}.
\]
Letting $z \to 0^+$ yields $2(f(1/2) - f(0)) + w/2 \le f'(0)$.
Independently, applying Theorem~\ref{thm:face-mix} at the midpoint $a = b = 1/2$ with steps $s, t$ and $l = 0$ retains strictness:
\[
  \Bound\biggl(\Skew(c, i, j),\; \frac{1}{2} f(0) + \frac{1}{2} f(1),\; f(1/2) - \frac{w}{4}\biggr),
\]
equivalently $\Bound\bigl(\Skew(c, i, j),\, f(1) - f(0),\, 2(f(1/2) - f(0)) - w/2\bigr)$.
Combining this with $2(f(1/2) - f(0)) \le f'(0) - w/2$ yields $\Bound(\Skew(c, i, j), f(1) - f(0), f'(0) - w)$, which is~\eqref{eq:face-tangent}.
\end{proof}

\section{Singular Two-Axis Quantile Comparison}
\label{sec:two-axes}

We now prove the abstract two-axis inequality that turns Corollary~\ref{cor:face-tangent} into a bilinear bound on the boundary values $F_{ij}(0, 0) = E_{ij}$.
This replaces a critical Borell--Brascamp--Lieb limit while preserving strictness under $P$.

\begin{definition}[Axis density and tangent data]
\label{def:axis-tangent}
A function $f : \R \to \R$ is an \emph{axis density} if $f$ is differentiable on $\R$, $f(s) > 0$ for all $s \in \R$, $f$ is integrable on $(0,\infty)$, and $\lim_{s \to +\infty} f(s) = 0$.
Given a proposition $P$, an axis density $f$, a positive function $g : \R \to (0,\infty)$, and a function $\kappa : \R \to \R$, we say that $(f, g, \kappa)$ satisfies the \emph{$P$-tangent condition} if $\kappa$ is continuous on $\R$, $\kappa$ is integrable on $(0,\infty)$, and for all $s, t > 0$,
\begin{equation}
  \label{eq:tangent-cond}
  \Bound\biggl(P,\; \log g(t) - \log f(s),\; \frac{(t - s) f'(s) + t\,\kappa(s)}{f(s)}\biggr).
\end{equation}
\end{definition}

\begin{lemma}[Singular quantile map]
\label{lem:singular-quantile}
If $f$ is an axis density, then the singular upper-tail map $H(s) := \int_s^\infty \frac{f(u)}{u}\,du$ is a strictly decreasing $C^1$ bijection from $(0,\infty)$ onto $(0,\infty)$.
Its inverse $x : (0,\infty) \to (0,\infty)$ satisfies
\[
  x'(t) = -\frac{x(t)}{f(x(t))} \quad (t > 0), \qquad \lim_{t \to 0^+} x(t) = +\infty, \qquad \lim_{t \to +\infty} x(t) = 0.
\]
\end{lemma}

\begin{proof}
For any $s > 0$, $0 < f(u)/u \le f(u)/s$ on $(s,\infty)$, so $u \mapsto f(u)/u$ is integrable on $(s,\infty)$ and $H'(s) = -f(s)/s < 0$, with $\lim_{s \to +\infty} H(s) = 0$.
Near $0^+$, since $f$ is continuous and $f(0) > 0$, pick $b > 0$ such that $f(u) > c := f(0)/2$ on $(0, b]$.
For any $t > 0$, setting $a := b\,e^{-t/c} \in (0, b)$ gives
\[
  H(a) \ge \int_a^b \frac{c}{u}\,du = c \log \frac{b}{a} = t.
\]
By the intermediate value theorem, $H$ maps $(0,\infty)$ bijectively onto $(0,\infty)$, and its inverse $x$ has derivative $1/H'(x(t)) = -x(t)/f(x(t))$ and the stated boundary limits.
\end{proof}

\begin{theorem}[Singular two-axis comparison]
\label{thm:two-axes}
Let $P$ be a proposition, and suppose $(f, g, \kappa)$ and $(g, f, \eta)$ both satisfy the $P$-tangent condition (Definition~\ref{def:axis-tangent}).
Assume further that
\[
  f(0) - \int_0^\infty \kappa(u)\,du > 0 \qquad \text{and} \qquad g(0) - \int_0^\infty \eta(u)\,du > 0.
\]
Then
\begin{equation}
  \label{eq:two-axes}
  \Bound\biggl(P,\; \Bigl(f(0) - \int_0^\infty \kappa(u)\,du\Bigr)\Bigl(g(0) - \int_0^\infty \eta(u)\,du\Bigr),\; f(0)\,g(0)\biggr).
\end{equation}
\end{theorem}

\begin{proof}
Let $x, y : (0,\infty) \to (0,\infty)$ be the singular quantile maps of $f$ and $g$ from Lemma~\ref{lem:singular-quantile}.
Define the balance function
\[
  B(t) := \int_{x(t)}^\infty \kappa(u)\,du + f(x(t))\biggl(\frac{x(t)}{y(t)} - 1\biggr) \qquad (t > 0).
\]
Differentiating with respect to $t > 0$ using $x' = -x/f(x)$ and $y' = -y/g(y)$ yields, writing $s = x(t)$ and $\tau = y(t)$ for brevity,
\begin{align*}
  B'(t)
  &= -\kappa(s)\Bigl(-\frac{s}{f(s)}\Bigr) + f'(s)\Bigl(-\frac{s}{f(s)}\Bigr)\Bigl(\frac{s}{\tau} - 1\Bigr) + f(s)\,\frac{-(s/f(s))\tau - s(-\tau/g(\tau))}{\tau^2} \\
  &= \frac{s}{\tau}\biggl(\frac{(\tau - s)f'(s) + \tau\,\kappa(s)}{f(s)} - \Bigl(1 - \frac{f(s)}{g(\tau)}\Bigr)\biggr).
\end{align*}
Since $1 - \frac{f(s)}{g(\tau)} \le \log\frac{g(\tau)}{f(s)} = \log g(\tau) - \log f(s)$ (from $\log u \le u - 1$ at $u = f(s)/g(\tau)$), the $P$-tangent condition~\eqref{eq:tangent-cond} multiplied by $s/\tau > 0$ gives
\[
  \Bound\bigl(P,\; 0,\; B'(t)\bigr) \qquad (\forall\, t > 0).
\]
Hence $\Bound(P, B(t), B(u))$ whenever $0 < t < u$.

As $t \to 0^+$, we have $x(t) \to +\infty$, so $\int_{x(t)}^\infty \kappa(u)\,du - f(x(t)) \to 0$.
Because $f(x(t))\frac{x(t)}{y(t)} > 0$, we have $\int_{x(t)}^\infty \kappa(u)\,du - f(x(t)) \le B(t) \le B(1/2)$ for all $t \in (0, 1/2)$, whence $0 \le B(1/2)$.
Together with $\Bound(P, B(1/2), B(1))$, this yields
\[
  \Bound(P,\; 0,\; a), \qquad \text{where } a := B(1).
\]
By symmetry, the companion balance function $\widetilde{B}(t) := \int_{y(t)}^\infty \eta(u)\,du + g(y(t))(\frac{y(t)}{x(t)} - 1)$ satisfies $b := \widetilde{B}(1) \ge 0$.

Now for every $t > 1$, monotonicity $a = B(1) \le B(t)$ rearranges to
\[
  a + f(x(t)) - \int_{x(t)}^\infty \kappa(u)\,du \le f(x(t))\,\frac{x(t)}{y(t)},
\]
and symmetrically
\[
  b + g(y(t)) - \int_{y(t)}^\infty \eta(u)\,du \le g(y(t))\,\frac{y(t)}{x(t)}.
\]
As $t \to +\infty$, both $x(t)$ and $y(t)$ tend to $0^+$, so the left-hand sides converge to $A := a + f(0) - \int_0^\infty \kappa > 0$ and $B^* := b + g(0) - \int_0^\infty \eta > 0$ respectively (note that $s \mapsto \int_s^\infty \kappa(u)\,du$ is continuous at $s = 0$ because $\kappa$ is continuous on $\R$ and integrable on $(0,\infty)$).
In particular, both left-hand sides are eventually positive for large $t$.
Multiplying the two inequalities cancels $\frac{x(t)}{y(t)} \cdot \frac{y(t)}{x(t)} = 1$, giving
\[
  \biggl(a + f(x(t)) - \int_{x(t)}^\infty \kappa\biggr)\biggl(b + g(y(t)) - \int_{y(t)}^\infty \eta\biggr) \le f(x(t))\,g(y(t))
\]
for all sufficiently large $t$.
Taking $t \to +\infty$ yields $A B^* \le f(0)\,g(0)$.
Finally, since $\Bound(P, f(0) - \int_0^\infty \kappa, A)$, $g(0) - \int_0^\infty \eta > 0$, and $g(0) - \int_0^\infty \eta \le B^*$, we obtain
\[
  \Bound\biggl(P,\; \Bigl(f(0) - \int_0^\infty \kappa\Bigr)\Bigl(g(0) - \int_0^\infty \eta\Bigr),\; A B^*\biggr),
\]
and composing with $A B^* \le f(0)\,g(0)$ yields~\eqref{eq:two-axes}.
\end{proof}

\section{Rigidity of Smoothed Maximizers}
\label{sec:rigidity}

We now apply Theorem~\ref{thm:two-axes} to the reflected gap slices $f(s) := F_{ij}(0, s)$ and $g(t) := F_{ji}(0, t) = F_{ij}(t, 0)$ for distinct labels $i \ne j$ at an $r$-stable codebook $c \in E^\iota$.

\subsection{Derivatives and moments along the gap slice}

For $y \in \R^\iota$, $i, j \in \iota$, and $v, w, u \in \R$, put $\xi := u + y_i + v - (y_j + w)$ and define the bounded continuous fluxes
\begin{align*}
  R_{ij}(y; v, w, u) &:= \xi\,\fac_{ij}(y; v, w, u), \\
  L_{ij}(y; v, w, u) &:= -R_{ij}(y; v, w, u) + \varphi(\xi)\,\sum_{k \in \mathrm{rest}(i,j)} \partial_k \wall_{\mathrm{rest}(i,j)}(y, u + y_i + v).
\end{align*}
Since $|x\varphi(x)| \le 1$, we have $|R_{ij}| \le 1$ and $|L_{ij}| \le 1 + |\mathrm{rest}(i,j)|$.
Directly differentiating $\fac_{ij}(y; v(z), w(z), u(z))$ gives
\[
  \frac{d}{dz}\fac_{ij}(y; v(z), w(z), u(z)) = \bigl(u'(z) + v'(z)\bigr)L_{ij} + w'(z) R_{ij}.
\]
In particular, $\frac{\partial}{\partial u}\fac_{ij} = L_{ij}$, so Gaussian integration by parts in $u$ gives
\begin{equation}
  \label{eq:flux-diff}
  \int_{\R} L_{ij}\,d\gamma_1(u) - \int_{\R} R_{ij}\,d\gamma_1(u)
  = \int_{\R} (u - \xi)\,\fac_{ij}\,d\gamma_1(u)
  = \bigl(w - v - (y_i - y_j)\bigr)\,\jnt_{ij}(y; v, w).
\end{equation}
Differentiating under the integral sign along linear paths $(v(z), w(z))$ with constant velocities $(a, b)$ shows that $z \mapsto F_{ij}(v(z), w(z))$ is differentiable with derivative
\[
  \int_E \biggl(a\int_{\R} L_{ij}\,d\gamma_1(u) + b\int_{\R} R_{ij}\,d\gamma_1(u)\biggr)d\gamma(x).
\]

Introduce the weighted gap density and change function
\begin{align}
  \label{eq:weighted-change-def}
  \mathrm{weighted}_{ij}(s) &:= \int_E \bigl(s_{r,c}(x)_i - s_{r,c}(x)_j\bigr)\,\jnt_{ij}\bigl(s_{r,c}(x); 0, s\bigr)\,d\gamma(x), \\
  \mathrm{change}_{ij}(s) &:= \rho_{ij}\,s\,F_{ij}(0, s) - \mathrm{weighted}_{ij}(s).
\end{align}

\begin{lemma}[Axis, tangent, and mass identities for $F_{ij}(0, \cdot)$]
\label{lem:face-tangent-data}
Let $r \in \R$, $c \in E^\iota$, and $i \ne j$ in $\iota$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item The slice $f(s) := F_{ij}(0, s)$ is an axis density (Definition~\ref{def:axis-tangent}), and $\mathrm{change}_{ij}$ is continuous on $\R$ and integrable on $(0,\infty)$.
  \item For all $s, t \in \R$,
  \begin{equation}
    \label{eq:transverse-deriv}
    \frac{d}{dz}\Big|_{z=0} F_{ij}(zt, s - zs) = (t - s)f'(s) + t\bigl(s\,f(s) - \mathrm{weighted}_{ij}(s)\bigr).
  \end{equation}
  Consequently, $(F_{ij}(0, \cdot),\, F_{ji}(0, \cdot),\, \mathrm{change}_{ij})$ satisfies the $\Skew(c, i, j)$-tangent condition.
  \item We have the exact integrals
  \begin{equation}
    \label{eq:weighted-and-moment}
    \int_0^\infty \mathrm{weighted}_{ij}(s)\,ds = \mathrm{excess}_{ij}, \qquad
    \int_0^\infty s\,F_{ij}(0, s)\,ds = E_{ij} + \deg_i + \mathrm{excess}_{ij}.
  \end{equation}
  In particular, whenever $\mathrm{excess}_{ij} = \frac{r}{2} p_i \norm{c_i - c_j}^2$,
  \begin{equation}
    \label{eq:change-mass}
    \int_0^\infty \mathrm{change}_{ij}(s)\,ds = \rho_{ij}(E_{ij} - D_i).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We first evaluate the pointwise $s$-integrals of $\jnt_{ij}(y; 0, s)$ for fixed $y \in \R^\iota$ and $i \ne j$.
Using Lemma~\ref{lem:phi-strict} and Tonelli's theorem (since $\fac_{ij} > 0$),
\[
  \int_0^\infty \jnt_{ij}(y; 0, s)\,ds = \int_{\R} \biggl(\int_0^\infty \varphi(u + y_i - y_j - s)\,ds\biggr)\wall_{\mathrm{rest}(i,j)}(y, u + y_i)\,d\gamma_1(u) = \win_i(y),
\]
because $\Phi(u + y_i - y_j)\wall_{\mathrm{rest}(i,j)}(y, u + y_i) = \wall_{\mathrm{others}(i)}(y, u + y_i)$.
Likewise, writing $\Delta(u) := u + y_i - y_j$, the second identity in~\eqref{eq:gap-moments} together with~\eqref{eq:win-moment} gives
\begin{align*}
  \int_0^\infty s\,\jnt_{ij}(y; 0, s)\,ds
  &= \int_{\R} \bigl(\varphi(\Delta(u)) + \Delta(u)\Phi(\Delta(u))\bigr)\,\wall_{\mathrm{rest}(i,j)}(y, u + y_i)\,d\gamma_1(u) \\
  &= \tie_{ij}(y) + \sum_{k \in \mathrm{others}(i)} \tie_{ik}(y) + (y_i - y_j)\win_i(y).
\end{align*}
Applying Fubini--Tonelli over $(x, s) \in E \times (0,\infty)$ (where $\int_0^\infty \jnt_{ij}(s_{r,c}(x); 0, s)\,ds = \win_i(s_{r,c}(x)) \le 1$ and $|s_{r,c}(x)_i - s_{r,c}(x)_j| \in L^1(\gamma)$) proves that $f$ is integrable on $(0,\infty)$, that both $s f(s)$ and $\mathrm{weighted}_{ij}(s)$ are integrable on $(0,\infty)$, and that~\eqref{eq:weighted-and-moment} holds.
Moreover, $f$ is positive and differentiable on $\R$ with $f'(s) = \int_E \int_{\R} R_{ij}(s_{r,c}(x); 0, s, u)\,d\gamma_1(u)\,d\gamma(x)$, and dominated convergence yields $f(s) \to 0$ as $s \to +\infty$ and continuity of $\mathrm{weighted}_{ij}$ and $\mathrm{change}_{ij}$, proving~(i).

For~(ii), at $(v, w) = (0, s)$ with velocities $(a, b) = (t, -s)$, equation~\eqref{eq:flux-diff} implies the pointwise identity
\[
  t \int L_{ij} - s \int R_{ij} = (t - s)\int R_{ij} + t\bigl(s - (y_i - y_j)\bigr)\jnt_{ij}(y; 0, s).
\]
Integrating over $x \in E$ gives~\eqref{eq:transverse-deriv}.
Substituting $D = (t - s)f'(s) + t(s f(s) - \mathrm{weighted}_{ij}(s))$ into Corollary~\ref{cor:face-tangent} and noting that $F_{ij}(t, 0) = F_{ji}(0, t)$ and $1 - \frac{2}{W_{ij}} = \rho_{ij}$ gives
\[
  \frac{D}{f(s)} - \frac{2st}{W_{ij}} = \frac{(t - s)f'(s) + t\bigl(\rho_{ij}\,s\,f(s) - \mathrm{weighted}_{ij}(s)\bigr)}{f(s)} = \frac{(t - s)f'(s) + t\,\mathrm{change}_{ij}(s)}{f(s)},
\]
verifying the $\Skew(c,i,j)$-tangent condition.

For~(iii), combining~\eqref{eq:weighted-and-moment} with $\mathrm{excess}_{ij} = \frac{r}{2}p_i\norm{c_i - c_j}^2$ and the identity $(\rho_{ij} - 1)\frac{r}{2}p_i\norm{c_i - c_j}^2 = -\frac{2}{W_{ij}}\frac{r}{2}p_i\norm{c_i - c_j}^2 = -\rho_{ij} r p_i$ gives
\[
  \int_0^\infty \mathrm{change}_{ij}(s)\,ds = \rho_{ij}(E_{ij} + \deg_i) + (\rho_{ij} - 1)\,\mathrm{excess}_{ij} = \rho_{ij}(E_{ij} + \deg_i - r p_i) = \rho_{ij}(E_{ij} - D_i).
  \qedhere
\]
\end{proof}

\subsection{From stability to regularity}

We call a codebook $c : \iota \to E$ \emph{regular} if it is centered and equidistant (allowing collapse to $0$):
\[
  \sum_{i \in \iota} c_i = 0 \qquad \text{and} \qquad \norm{c_i - c_j} = \norm{c_k - c_l} \quad (\forall\, i \ne j,\; k \ne l).
\]

\begin{theorem}[Rigidity of $r$-stable configurations and smoothed maximizers]
\label{thm:rigidity}
Let $r \in \R$ and $c \in E^\iota$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item If $c$ is $r$-stable (Definition~\ref{def:stable}), then for every $i \ne j$ in $\iota$,
  \[
    \neg\,\Skew(c, i, j) \qquad \text{and} \qquad \bigl(c_i \ne c_j \implies D_i = E_{ij}\bigr).
  \]
  Consequently, all pairwise distances $\norm{c_i - c_j}$ ($i \ne j$) are equal; moreover, if $r > 0$ and $c$ is injective, then $p_i = p_j$ for all $i, j \in \iota$.
  \item If $r > 0$, $N < d = \dim_{\R} E$, and $c$ is a global maximizer of $J_r$, then $c$ is regular.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), fix $i \ne j$ and let $w := E_{ij} > 0$, $a := D_i \ge 0$, $b := D_j \ge 0$, and $\rho := \rho_{ij} = \rho_{ji} \in [0, 1)$.
By $r$-stability, $w^2 \le ab$, and by Lemma~\ref{lem:face-tangent-data}(iii),
\[
  F_{ij}(0, 0) - \int_0^\infty \mathrm{change}_{ij} = w - \rho(w - a) = (1 - \rho)w + \rho a > 0,
\]
and similarly $F_{ji}(0, 0) - \int_0^\infty \mathrm{change}_{ji} = w - \rho(w - b) > 0$.
Because $\Skew(c, j, i) \iff \Skew(c, i, j)$, Lemma~\ref{lem:face-tangent-data}(ii) and Theorem~\ref{thm:two-axes} yield
\begin{equation}
  \label{eq:rigidity-upper}
  \Bound\Bigl(\Skew(c, i, j),\; \bigl(w - \rho(w - a)\bigr)\bigl(w - \rho(w - b)\bigr),\; w^2\Bigr).
\end{equation}
On the other hand, expanding the left-hand side directly gives the exact identity
\begin{equation}
  \label{eq:rigidity-lower}
  \bigl(w - \rho(w - a)\bigr)\bigl(w - \rho(w - b)\bigr) - w^2
  = \rho(1 - \rho)\,w\,(a + b - 2w) + \rho^2(ab - w^2).
\end{equation}
Because $a, b \ge 0$ and $ab \ge w^2$, we have $(a + b)^2 - 4w^2 = (a - b)^2 + 4(ab - w^2) \ge 0$, hence $a + b - 2w \ge 0$.
Thus both summands on the right-hand side of~\eqref{eq:rigidity-lower} are nonnegative, so $(w - \rho(w - a))(w - \rho(w - b)) \ge w^2$.
Comparing with~\eqref{eq:rigidity-upper} immediately forces $\neg\Skew(c, i, j)$.

If in addition $c_i \ne c_j$, then $\rho = \norm{c_i - c_j}^2/(2 + \norm{c_i - c_j}^2) > 0$ and $1 - \rho > 0$.
Since the sum of the two nonnegative terms in~\eqref{eq:rigidity-lower} is at most $0$, the first term must vanish, forcing $a + b = 2w$, i.e.\ $b = 2w - a$.
Substituting into $w^2 \le ab = a(2w - a)$ gives $(a - w)^2 \le 0$, whence $a = w$, i.e.\ $D_i = E_{ij}$.

Now let $i, j, k \in \iota$ with $i \ne k$ and $j \ne k$.
If $i \ne j$, then $\neg\Skew(c, i, j)$ gives $2\ip{c_i - c_k}{c_i - c_j} = \norm{c_i - c_j}^2$, so
\[
  \norm{c_j - c_k}^2 = \norm{(c_i - c_k) - (c_i - c_j)}^2 = \norm{c_i - c_k}^2 - 2\ip{c_i - c_k}{c_i - c_j} + \norm{c_i - c_j}^2 = \norm{c_i - c_k}^2,
\]
and hence $\norm{c_i - c_k} = \norm{c_j - c_k}$ (trivially true if $i = j$).
For arbitrary $i \ne j$ and $k \ne l$, if $k = j$ then $\norm{c_i - c_j} = \norm{c_l - c_j} = \norm{c_k - c_l}$; otherwise $\norm{c_i - c_j} = \norm{c_k - c_j} = \norm{c_j - c_k} = \norm{c_l - c_k} = \norm{c_k - c_l}$.
Thus all pairwise distances are equal.

If $c$ is injective, then $E_{ak} = D_a$ for every $k \ne a$, so $\deg_a = (N - 1)D_a$.
For any $i \ne j$, $D_i = E_{ij} = E_{ji} = D_j$, hence $\deg_i = \deg_j$ and $r p_i = D_i + \deg_i = D_j + \deg_j = r p_j$; dividing by $r > 0$ gives $p_i = p_j$.

For~(ii), Proposition~\ref{prop:psd-face} ensures that $c$ is $r$-stable, so all pairwise distances are equal by~(i), and Proposition~\ref{prop:first-second}(ii) gives $\sum_i p_i c_i = 0$.
Pick any $k \in \iota$.
If $c$ is injective, then $p_i = p_k > 0$ for all $i$, so $p_k \sum_i c_i = \sum_i p_i c_i = 0$, whence $\sum_i c_i = 0$.
If $c$ is not injective, then $c_i = c_j$ for some $i \ne j$; by equidistance, $\norm{c_l - c_k} = \norm{c_i - c_j} = 0$ for every $l \ne k$, so $c_l = c_k$ for all $l \in \iota$.
Then $(\sum_l p_l) c_k = 0$ with $\sum_l p_l > 0$ forces $c_k = 0$, so $c \equiv 0$ and $\sum_l c_l = 0$.
Thus $c$ is regular.
\end{proof}

\section{Gram Reduction, Optimal Radius, and the Zero-Noise Limit}
\label{sec:limit}

It remains to compute the optimal value over regular codebooks, remove the smoothing noise by rescaling $r \to 0^+$, and lift the bound from $N < d$ to every dimension.

\begin{lemma}[Gram invariance of $\val$]
\label{lem:gram-value}
Let $E$ and $F$ be finite-dimensional real inner product spaces, and let $c : \iota \to E$ and $b : \iota \to F$ satisfy $\ip{c_i}{c_j}_E = \ip{b_i}{b_j}_F$ for all $i, j \in \iota$.
Then $\val(c) = \val(b)$.
In particular, $\val(L \circ c) = \val(c)$ for every linear isometry $L : E \to F$.
\end{lemma}

\begin{proof}
Define $T_c : E \to \R^\iota$ by $T_c(x)_i := \ip{c_i}{x}_E$ and $T_b : F \to \R^\iota$ similarly.
For every $u \in \R^\iota$, the characteristic function of $(T_c)_* \gamma_E$ at $u$ is
\[
  \int_E \exp\bigl(i\ip{T_c(x)}{u}\bigr)\,d\gamma_E(x)
  = \int_E \exp\biggl(i\Bigl\langle x, \sum_{k \in \iota} u_k c_k\Bigr\rangle\biggr)\,d\gamma_E(x)
  = \exp\biggl(-\frac{1}{2}\Bigl\|\sum_{k \in \iota} u_k c_k\Bigr\|_E^2\biggr).
\]
Because $\norm{\sum_k u_k c_k}_E^2 = \sum_{k,l} u_k u_l \ip{c_k}{c_l}_E = \norm{\sum_k u_k b_k}_F^2$, the pushforward measures $(T_c)_* \gamma_E$ and $(T_b)_* \gamma_F$ on $\R^\iota$ have identical characteristic functions and are therefore equal.
Since $\norm{c_i}_E^2 = \norm{b_i}_F^2$ for every $i \in \iota$,
\[
  \val(c) = \int_{\R^\iota} \pk\Bigl(z_i - \frac{1}{2}\norm{c_i}_E^2\Bigr)\,d((T_c)_* \gamma_E)(z)
  = \int_{\R^\iota} \pk\Bigl(z_i - \frac{1}{2}\norm{b_i}_F^2\Bigr)\,d((T_b)_* \gamma_F)(z) = \val(b). \qedhere
\]
\end{proof}

Now let $(e_i)_{i \in \iota}$ be the standard orthonormal basis of $\R^\iota$, define the barycenter $b_\iota := \frac{1}{N}\sum_{i \in \iota} e_i$, and define the \emph{standard centered simplex template} $v : \iota \to \R^\iota$ by
\[
  v_i := e_i - b_\iota \qquad (i \in \iota).
\]
Direct calculation verifies:
\[
  \sum_{i \in \iota} v_i = 0, \qquad
  \ip{v_i}{b_\iota} = 0, \qquad
  \ip{v_i}{v_j} = \delta_{ij} - \frac{1}{N}, \qquad
  \norm{v_i}^2 = \sigma_N, \qquad
  \norm{v_i - v_j}^2 = 2 \quad (i \ne j).
\]

\begin{lemma}[Radial evaluation and optimization]
\label{lem:radial}
Assume $N = |\iota| \ge 2$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $M_N > 0$ and $\alpha_N = M_N / \sigma_N > 0$.
  \item For every $a \ge 0$,
  \[
    \val(a v) = a M_N - \frac{a^2}{2}\sigma_N \le V_N^* = \frac{M_N^2}{2\sigma_N},
  \]
  with equality at $a = \alpha_N$.
  \item Every regular codebook $c : \iota \to E$ satisfies $\val(c) \le V_N^*$.
  Moreover, every centered codebook $c : \iota \to E$ with $\norm{c_i - c_j}^2 = 2\alpha_N^2$ for all $i \ne j$ satisfies $\val(c) = V_N^*$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), suppose toward a contradiction that $M_N \le 0$.
For each $k \in \iota$, $\max_l z_l - z_k \ge 0$ everywhere on $\R^\iota$ and has Gaussian integral $M_N - 0 \le 0$, so $\max_l z_l = z_k$ $\gamma_{\R^\iota}$-a.e.
Choosing distinct $i \ne j$ in $\iota$ gives $z_i = z_j$ a.e., whence $0 = \int (z_i - z_j)^2\,d\gamma_{\R^\iota} = \norm{e_i - e_j}^2 = 2$, a contradiction.
Thus $M_N > 0$, and since $\sigma_N = 1 - 1/N > 0$ we get $\alpha_N > 0$.

For~(ii), for $a \ge 0$ and $z \in \R^\iota$ we have $s_{1, av}(z)_i = a z_i - \bigl(a\ip{b_\iota}{z} + \frac{a^2}{2}\sigma_N\bigr)$, so
\[
  \pk\bigl(s_{1, av}(z)\bigr) = a\,\pk(z) - a\ip{b_\iota}{z} - \frac{a^2}{2}\sigma_N.
\]
Integrating against $\gamma_{\R^\iota}$ and using $\int \ip{b_\iota}{z}\,d\gamma_{\R^\iota}(z) = 0$ yields $\val(a v) = a M_N - \frac{a^2}{2}\sigma_N$.
Completing the square gives $V_N^* - \bigl(a M_N - \frac{a^2}{2}\sigma_N\bigr) = \frac{(a\sigma_N - M_N)^2}{2\sigma_N} \ge 0$, with equality at $a = M_N / \sigma_N = \alpha_N$.

For~(iii), observe first that if $c : \iota \to E$ and $b : \iota \to F$ are both centered ($\sum c_i = 0$ and $\sum b_i = 0$) and have identical pairwise squared distances $\norm{c_i - c_j}_E^2 = \norm{b_i - b_j}_F^2$ for all $i, j$, then they have identical Gram matrices: indeed, expanding $\sum_j \norm{c_i - c_j}^2 = N\norm{c_i}^2 + \sum_j \norm{c_j}^2$ and summing over $i$ yields $2N\sum_j \norm{c_j}^2 = \sum_{i,j}\norm{c_i - c_j}^2$, which determines $\sum_j \norm{c_j}^2$, hence each $\norm{c_i}^2$, and hence each $\ip{c_i}{c_j} = \frac{1}{2}(\norm{c_i}^2 + \norm{c_j}^2 - \norm{c_i - c_j}^2)$.
Now if $c$ is regular, pick any $k \ne l$ and set $a := \sqrt{\norm{c_k - c_l}^2 / 2} \ge 0$; then $c$ and $a v$ are both centered with identical pairwise squared distances, so Lemma~\ref{lem:gram-value} and~(ii) give $\val(c) = \val(a v) \le V_N^*$.
When $\norm{c_i - c_j}^2 = 2\alpha_N^2$ for all $i \ne j$, the same argument with $a = \alpha_N$ gives $\val(c) = \val(\alpha_N v) = V_N^*$.
\end{proof}

We now remove the Gaussian smoothing by rescaling and finish the proof of Theorem~\ref{thm:main}.

\begin{proposition}[Dimension-uniform upper bound on $\val$ in every dimension]
\label{prop:value-le}
Let $N = |\iota| \ge 2$ and let $E$ be any finite-dimensional real inner product space (of any dimension $d \ge 0$).
Then $\val(b) \le V_N^*$ for every $b : \iota \to E$ (sharp whenever $d \ge N - 1$).
\end{proposition}

\begin{proof}
We first assume $N < \dim_{\R} E$.
Suppose for contradiction that $\val(b) > V_N^*$ for some $b : \iota \to E$, and set
\[
  r := \frac{\val(b) - V_N^*}{N^2 + N + 1} > 0.
\]
Observe that for any $q : \iota \to E$ and $r > 0$, we have $s_{1, rq}(x)_i = r\,s_{r,q}(x)_i$, so $\pk(s_{1, rq}(x)) = r\,\pk(s_{r,q}(x))$ and hence
\begin{equation}
  \label{eq:scaled-value}
  \val(r q) = r \int_E \pk(s_{r,q}(x))\,d\gamma(x).
\end{equation}
Also, integrating~\eqref{eq:smooth-sandwich-pt} against $\gamma$ gives
\begin{equation}
  \label{eq:smooth-sandwich}
  \int_E \pk(s_{r,q}(x))\,d\gamma(x) - N \le J_r(q) \le \int_E \pk(s_{r,q}(x))\,d\gamma(x) + N^2.
\end{equation}
By Proposition~\ref{prop:attainment}, let $c \in E^\iota$ be a global maximizer of $J_r$.
Since $N < \dim_{\R} E$, Theorem~\ref{thm:rigidity}(ii) shows that $c$ is regular, whence $r c$ is also regular; by Lemma~\ref{lem:radial}(iii) and~\eqref{eq:scaled-value},
\[
  r \int_E \pk(s_{r,c}(x))\,d\gamma(x) = \val(rc) \le V_N^*.
\]
On the other hand, setting $q := r^{-1} b$ gives $r \int_E \pk(s_{r,q}(x))\,d\gamma(x) = \val(b)$ by~\eqref{eq:scaled-value}.
Using~\eqref{eq:smooth-sandwich} and $J_r(q) \le J_r(c)$ yields
\[
  \int_E \pk(s_{r,q}(x))\,d\gamma(x) - N \le J_r(q) \le J_r(c) \le \int_E \pk(s_{r,c}(x))\,d\gamma(x) + N^2.
\]
Multiplying by $r > 0$ gives
\[
  \val(b) - r N \le \val(rc) + r N^2 \le V_N^* + r N^2,
\]
so $\val(b) - V_N^* \le r(N^2 + N) < r(N^2 + N + 1) = \val(b) - V_N^*$, a contradiction.
Hence $\val(b) \le V_N^*$ whenever $N < \dim_{\R} E$.

For arbitrary $E$, let $m := \dim_{\R} E + N + 1$ and $F := \R^m$.
Since $\dim_{\R} E \le m$, there exists a linear isometry $L : E \to F$.
By Lemma~\ref{lem:gram-value} and the large-dimension case ($N < m$), $\val(b) = \val(L \circ b) \le V_N^*$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(i) follows immediately from Lemma~\ref{lem:radial}(i), Lemma~\ref{lem:distortion-eq}, and Proposition~\ref{prop:value-le}: for every $b : \iota \to E$,
\[
  \dist(b) = d - 2\,\val(b) \ge d - 2 V_N^* = d - \frac{M_N^2}{1 - 1/N}.
\]
For~(ii), assume $N \le d + 1$.
Let $S := \mathrm{span}\{v_i : i \in \iota\} \subseteq \R^\iota$.
Because $\ip{v_i}{b_\iota} = 0$ for all $i$ while $\ip{e_i}{b_\iota} = 1/N > 0$ (so $b_\iota \ne 0$), $S$ is a proper subspace of $\R^\iota$, hence $\dim_{\R} S \le N - 1 \le d = \dim_{\R} E$.
Therefore there exists a linear isometry $L : S \to E$.
Setting $c_i := \alpha_N L(v_i) \in E$ gives $\ip{L(v_i)}{L(v_j)}_E = \ip{v_i}{v_j}_{\R^\iota}$, whence
\[
  \sum_{i \in \iota} c_i = \alpha_N L\biggl(\sum_{i \in \iota} v_i\biggr) = 0, \qquad
  \norm{c_i - c_j}_E^2 = \alpha_N^2 \norm{v_i - v_j}_{\R^\iota}^2 = 2\alpha_N^2 \quad (i \ne j),
\]
establishing existence of a centered regular simplex satisfying~\eqref{eq:simplex-cond}.
Finally, for \emph{any} $c : \iota \to E$ satisfying~\eqref{eq:simplex-cond}, Lemma~\ref{lem:distortion-eq} and Lemma~\ref{lem:radial}(iii) yield
\[
  \dist(c) = d - 2\,\val(c) = d - 2 V_N^* = d - \frac{M_N^2}{1 - 1/N},
\]
which by~(i) satisfies $\dist(c) \le \dist(b)$ for every $b : \iota \to E$.
\end{proof}

\section{Lean 4 Formalization and Verification}
\label{sec:formalization}

The complete proof of Theorem~\ref{thm:main} is formally verified in Lean~4 using toolchain \nolinkurl{leanprover/lean4:v4.35.0} and Mathlib (pinned to \nolinkurl{v4.35.0}, commit \nolinkurl{56a005855ea17e0b0958f73ec801ae140b0a1679}), organized across $31$ modules ($3{,}653$ lines total, importing only Mathlib and modules inside \nolinkurl{TruthMines.Quantization}) in the public repository at pinned commit
\begin{center}
  \url{https://github.com/tomato414941/truth-mines/tree/5091edcde44697858e988ef8a37c9df02d80f4da/TruthMines/Quantization}
\end{center}
Table~\ref{tab:modules} summarizes all $31$ modules in dependency order together with their line counts and primary declarations.

\paragraph{Theorem correspondence.}
In \nolinkurl{Tarpey.lean}, \nolinkurl{TruthMines.Quantization.distortion_bound} formalizes Theorem~\ref{thm:main}(i) (with positivity of \nolinkurl{price} and \nolinkurl{radiusFactor} proved as \nolinkurl{TruthMines.Quantization.price_pos} and \nolinkurl{TruthMines.Quantization.radius_pos} in \nolinkurl{Radial.lean}), and \nolinkurl{TruthMines.Quantization.tarpey} formalizes Theorem~\ref{thm:main}(ii) under the Lean typeclass assumptions \nolinkurl{[Fintype} $\iota$\nolinkurl{]}, \nolinkurl{[DecidableEq} $\iota$\nolinkurl{]}, \nolinkurl{[Nontrivial} $\iota$\nolinkurl{]}, \nolinkurl{[NormedAddCommGroup E]}, \nolinkurl{[InnerProductSpace} $\R$ \nolinkurl{E]}, \nolinkurl{[FiniteDimensional} $\R$ \nolinkurl{E]}, \nolinkurl{[MeasurableSpace E]}, and \nolinkurl{[BorelSpace E]} (where \nolinkurl{DecidableEq} is supplied classically and imposes no mathematical restriction), together with $\text{\nolinkurl{Fintype.card}}\ \iota \le \text{\nolinkurl{Module.finrank}}\ \R\ E + 1$.
The expository observations in Section~\ref{sec:intro} (the orthogonal-projection reduction to dimension $N - 1$, Remark~\ref{rem:geom}, and Remark~\ref{rem:uniqueness}) and the probabilistic characterization of $\sm$ in Section~\ref{sec:smoothing} are not formalized as separate Lean declarations.

\paragraph{Kernel verification and axiom audit.}
Building \nolinkurl{lake build TruthMines.Quantization.Tarpey} succeeds with zero errors and zero \nolinkurl{sorry} warnings (emitting only six unused-section-variable linter warnings), and running the repository verifier
\begin{center}
  \nolinkurl{python3 tools/verify_lean.py --compiled TruthMines/Quantization/*.lean}
\end{center}
confirms that all $31$ modules compile with zero \nolinkurl{sorry} warnings and no axioms outside [\nolinkurl{propext}, \nolinkurl{Classical.choice}, \nolinkurl{Quot.sound}] (which also excludes \nolinkurl{native_decide} and custom axioms); a direct source scan confirms zero occurrences of \nolinkurl{sorry}, \nolinkurl{admit}, \nolinkurl{native_decide}, \nolinkurl{unsafe}, \nolinkurl{implemented_by}, \nolinkurl{extern}, or custom \nolinkurl{axiom} declarations.
Direct inspection via \nolinkurl{#print axioms} on \nolinkurl{tarpey}, \nolinkurl{distortion_bound}, \nolinkurl{value_le}, \nolinkurl{Best.regular}, \nolinkurl{exists_best}, \nolinkurl{two_axes}, \nolinkurl{face_mix}, \nolinkurl{gaussian_marginal}, and \nolinkurl{radial_max} confirms that each declaration depends only on axioms in [\nolinkurl{propext}, \nolinkurl{Classical.choice}, \nolinkurl{Quot.sound}].

\begin{table}[htbp]
  \centering
  \caption{Lean~4 modules under \nolinkurl{TruthMines/Quantization/} at commit \nolinkurl{5091edcd} ($31$ files, $3{,}653$ lines).}
  \label{tab:modules}
  \footnotesize
  \renewcommand{\arraystretch}{0.95}
  \begin{tabular}{@{}l r >{\raggedright\arraybackslash}p{10.4cm}@{}}
    \toprule
    Module & Lines & Primary formalized results \\
    \midrule
    \nolinkurl{Tail.lean} & 140 & \nolinkurl{tail}, \nolinkurl{tail_deriv}, \nolinkurl{inverse_deriv}, \nolinkurl{Bound}, \nolinkurl{bound_of_deriv}, \nolinkurl{line_transport} \\
    \nolinkurl{Normal.lean} & 148 & \nolinkurl{bell}, \nolinkurl{Phi}, \nolinkurl{gap_mass}, \nolinkurl{gap_moment}, \nolinkurl{Phi_strict} \\
    \nolinkurl{Line.lean} & 97 & \nolinkurl{line_marginal} (1D Pr{\'e}kopa--Leindler with strictness) \\
    \nolinkurl{Marginal.lean} & 101 & \nolinkurl{UnitWeight}, \nolinkurl{quad_mix}, \nolinkurl{normal_marginal} \\
    \nolinkurl{Prekopa.lean} & 109 & \nolinkurl{gaussian_marginal} (Gaussian Pr{\'e}kopa--Leindler with Hilbert gain) \\
    \nolinkurl{Scores.lean} & 135 & \nolinkurl{wall}, \nolinkurl{win}, \nolinkurl{factor}, \nolinkurl{joint}, \nolinkurl{tie}, \nolinkurl{joint_formula}, \nolinkurl{joint_symm} \\
    \nolinkurl{Flux.lean} & 110 & \nolinkurl{ibp}, \nolinkurl{bounded_deriv}, \nolinkurl{partialWall}, \nolinkurl{rim}, \nolinkurl{win_moment} \\
    \nolinkurl{Winner.lean} & 105 & \nolinkurl{test}, \nolinkurl{seam}, \nolinkurl{test_deriv}, \nolinkurl{win_deriv}, \nolinkurl{seam_symm} \\
    \nolinkurl{Smoothing.lean} & 205 & \nolinkurl{win_sum}, \nolinkurl{smooth}, \nolinkurl{smooth_deriv}, \nolinkurl{peak}, \nolinkurl{smooth_lower}, \nolinkurl{smooth_upper}, \nolinkurl{smooth_gain} \\
    \nolinkurl{Placement.lean} & 126 & \nolinkurl{score}, \nolinkurl{width}, \nolinkurl{Skew}, \nolinkurl{wire_bound}, \nolinkurl{log_wall_mix} \\
    \nolinkurl{Correction.lean} & 155 & \nolinkurl{face}, \nolinkurl{face_mix}, \nolinkurl{face_tangent} \\
    \nolinkurl{Direction.lean} & 150 & \nolinkurl{rightFlux}, \nolinkurl{leftFlux}, \nolinkurl{flux_diff}, \nolinkurl{joint_deriv} \\
    \nolinkurl{Integration.lean} & 101 & \nolinkurl{positive_swap}, \nolinkurl{plain_swap}, \nolinkurl{joint_mass}, \nolinkurl{joint_moment} \\
    \nolinkurl{Gap.lean} & 119 & \nolinkurl{Axis}, \nolinkurl{Quantile}, \nolinkurl{Axis.quantile} \\
    \nolinkurl{Comparison.lean} & 119 & \nolinkurl{Tangent}, \nolinkurl{two_axes} (singular two-axis quantile comparison) \\
    \nolinkurl{Averages.lean} & 175 & \nolinkurl{prob}, \nolinkurl{edge}, \nolinkurl{degree}, \nolinkurl{diag}, \nolinkurl{excess}, \nolinkurl{weighted}, \nolinkurl{rate}, \nolinkurl{change}, \nolinkurl{change_mass}, \nolinkurl{face_axis} \\
    \nolinkurl{Objective.lean} & 109 & \nolinkurl{score_bound}, \nolinkurl{objective}, \nolinkurl{value}, \nolinkurl{objective_cont} \\
    \nolinkurl{Attainment.lean} & 131 & \nolinkurl{exists_best} (global maximizer for $J_r$, $r > 0$) \\
    \nolinkurl{Variation.lean} & 116 & \nolinkurl{moved}, \nolinkurl{speed}, \nolinkurl{objective_deriv}, \nolinkurl{Best}, \nolinkurl{Best.first} \\
    \nolinkurl{Centroid.lean} & 81 & \nolinkurl{Best.centroid}, \nolinkurl{Best.excess_eq}, \nolinkurl{Best.weighted_center} \\
    \nolinkurl{Hessian.lean} & 99 & \nolinkurl{acceleration}, \nolinkurl{changeValue_deriv}, \nolinkurl{Best.second} \\
    \nolinkurl{Perpendicular.lean} & 114 & \nolinkurl{spare}, \nolinkurl{square_mean}, \nolinkurl{independent_square}, \nolinkurl{vertical_term} \\
    \nolinkurl{Stability.lean} & 129 & \nolinkurl{transverse_deriv}, \nolinkurl{axis_tangent}, \nolinkurl{Stable}, \nolinkurl{Stable.rigid} \\
    \nolinkurl{Optimality.lean} & 82 & \nolinkurl{Best.quadratic}, \nolinkurl{Best.one}, \nolinkurl{Best.pair}, \nolinkurl{Best.stable} \\
    \nolinkurl{Regular.lean} & 97 & \nolinkurl{Regular}, \nolinkurl{Stable.bisector}, \nolinkurl{Stable.sides}, \nolinkurl{Stable.probs}, \nolinkurl{Best.regular} \\
    \nolinkurl{Coordinates.lean} & 89 & \nolinkurl{embedding}, \nolinkurl{gram_value}, \nolinkurl{isometry_value} \\
    \nolinkurl{Simplex.lean} & 106 & \nolinkurl{bary}, \nolinkurl{vertex}, \nolinkurl{shape}, \nolinkurl{vertex_gram}, \nolinkurl{vertex_side}, \nolinkurl{realization} \\
    \nolinkurl{Radial.lean} & 116 & \nolinkurl{price}, \nolinkurl{price_pos}, \nolinkurl{radiusFactor}, \nolinkurl{optimum}, \nolinkurl{radial}, \nolinkurl{radial_le}, \nolinkurl{radial_max} \\
    \nolinkurl{Similarity.lean} & 86 & \nolinkurl{centered_gram}, \nolinkurl{Regular.template}, \nolinkurl{Regular.value_le} \\
    \nolinkurl{Limit.lean} & 85 & \nolinkurl{scaled_value}, \nolinkurl{smooth_sandwich}, \nolinkurl{large_dimension}, \nolinkurl{value_le} \\
    \nolinkurl{Tarpey.lean} & 118 & \nolinkurl{distortion}, \nolinkurl{standard_moment}, \nolinkurl{distortion_eq}, \nolinkurl{distortion_bound}, \nolinkurl{template_eq}, \nolinkurl{tarpey} \\
    \bottomrule
  \end{tabular}
\end{table}

\FloatBarrier
\bibliographystyle{plain}
\bibliography{references}

\end{document}